\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.11in,top=1in,bottom=1.04in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{005B68}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={When should an attention memory be nonlinear?},
 pdfauthor={Joshua Nunley},pdfkeywords={attention, nonlinear approximation, channel simulation, common information}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries When should an attention memory be nonlinear?}
\author{Joshua Nunley}
\date{\small 31 December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
A reader can describe a request before a stream of values arrives. How much must it reveal for a linear memory to match a continuous one? We study a fixed finite attention matrix repeated on $k$ address coordinates, with an independently chosen scalar in $[-1,1]$ at every token tuple. The writer receives one deterministic description with at most $e^{kR}$ possibilities. Only the final state is perturbed. Each coordinate lies in $[-1,1]$ before perturbation and may change by up to $\sigma$. The reader must achieve absolute error $\varepsilon$ for every request, value array and perturbation. For nominal reads with fixed $0<\sigma<\varepsilon\le1/8$ and $\sigma\le1/10$, the logarithms of the minimum continuous and linear widths grow at rates given by conditional mutual information and conditional Wyner common information, respectively. We allow signed measurements and arbitrary decoding. For positive matrices the rates differ strictly whenever $R$ is below the logarithm of the number of distinct rows. The converse turns robustness into a bound on signed coefficients. The construction uses one representation per description for every request it covers. We also determine how late changes to the logits can make output entropy decisive. For nominal reads without preview, consider two tokens with weights $(.53,.47)$ or their reverse. At noise $1/16$ and tolerance $.1$ the minimum continuous and linear widths are one and two at one copy, and two and three at two copies.
\end{abstract}
\noindent{\small OpenAI Codex developed mathematical arguments and generated most of the text under the author's direction. The author has personally checked and understood parts of the paper. Section~\ref{sec:check} describes the contributions and verification limits.}

\section{What information has to survive?}\label{sec:product}

A memory must answer one of two requests. The first places $53\%$ of its weight on the first value and $47\%$ on the second. The other exchanges the weights. Both values can vary freely in $[-1,1]$. Their average is an obvious summary. Its worst possible error is $.06$, optimal among continuous one-number summaries without noise. Now allow the stored number, normalized to $[-1,1]$, to change by up to $1/16$. Keeping the average no longer guarantees accuracy $.1$. Neither does any other linear combination, even with the best decoder.

A small modification works. For an average $c$ write
\[
                    \frac{8c}{5+3|c|}.
\]
Two values with average near one must already be close to one. With average near zero they might be almost completely opposed. Uncertainty about the request thus consumes more of the error budget near the center, where the displayed function allocates finer resolution. Section~\ref{sec:finite} proves the guarantee and gives the exact optimum.

Repeat the rule on a Cartesian dictionary. A request selects one probability row of a public finite matrix $A$ in each of $k$ positions. Each token tuple has probability equal to the product of the corresponding entries. With positive entries this is softmax of a sum of logits. Each tuple has an independently variable scalar value in $[-1,1]$. For example, $k$ binary choices address $2^k$ free inputs to the writer, and only one scalar is requested. This limit isolates the cost of composing address coordinates. It says little directly about stacking network layers.

\begin{table}[t]
\centering
\caption{Repeating the two-token rule at the same noise $1/16$ and tolerance $.1$. The columns give exact widths and then limiting $k$th roots, rounded to six decimals. The last column gives the bases, strictly ordered by Corollary~\ref{cor:strict}, when the writer first sees a description of the request with at most $\lfloor e^{kR}\rfloor$ possible messages.}\label{tab:example}
\begin{tabular}{@{}lcccl@{}}
\toprule
Write & $k=1$ & $k=2$ & Base without preview & With preview, $0<R<\log 2$\\
\midrule
Continuous & 1 & 2 & 1.001803 & $e^{C_R}$\\
Linear & 2 & 3 & 1.060578 & $e^{J_R}$\\
\bottomrule
\end{tabular}
\end{table}

The separation concerns dependence on the \emph{values}. Keys and permissible requests can be preprocessed without charge. In the basic model the writer sees no request. The reader may be arbitrarily nonlinear. Its answer must be valid for every request, value array and allowed storage perturbation. Table~\ref{tab:example} collects the results at a common precision. The exponential gap survives even when a preview can reveal almost the entire request.

\subsection{Three rates}

View $A$ as a channel from request $X$ to token index $Y$. Sampling is a mathematical device. The reader returns a deterministic estimate of the mean. With natural logarithms, put
\[
 C=\max_{P_X} I(X;Y),\qquad
 J=\sup_{P_X}\min_{X\perp Y\mid Z} I(X,Y;Z),\qquad
 E=\max_{P_X} H(Y).
\]
The middle quantity in $C\le J\le E$ uses Wyner common information. All three are known in channel simulation \citep{wyner,crst,cuff}. Here each governs the logarithm of a different storage cost. We call $\lim b_k^{1/k}$ the price of a cost $b_k$ when this limit exists.

Suppose the reader can also correct the logits after storage. The correction can depend on the entire token tuple. Its range is bounded by $h$, and $\delta=\tanh(h/2)$. For example, with two equal nominal weights a correction can make the first weight as large as $(1+\delta)/2$. A correction can distinguish values even among tokens with identical nominal weights. The description of the correction is free and may be large.

\begin{table}[t]
\centering
\caption{Prices without preview for $0<\eps\le1/8$ and $0\le\delta\le1/8$. Each result holds for a single write and for a one-pass state. Noise affects only the final state. For preview rate $R$ replace $C,J,E$ by $C_R,J_R,E_R$ of Theorem~\ref{th:preview}.}\label{tab:summary}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity minimized & $\eps>\delta$ & $\eps<\delta$\\
\midrule
Bits in a deterministic summary & $e^C$ & $e^E$\\
Continuous state dimension, exact or with noise $1/k$ & $e^C$ & $e^E$\\
Linear state dimension with noise $1/k$ & $e^J$ & $e^E$\\
\bottomrule
\end{tabular}
\end{table}

For a continuous writer the key question at low correction is how well requests can be distinguished from a sampled token. We show how to store arbitrary values at this rate by projecting vectors against a fixed public list and merging the representations across blocks. Under noise, linear measurements must also reproduce the dependence between the request and the token via a common set of intermediate states. Box duality controls the cost of signed coefficients even when the decoder has no regularity. Larger corrections make the effective number of token indices decisive. Table~\ref{tab:summary} summarizes Theorems~\ref{th:product} and~\ref{th:linear}. At fixed linear storage noise $\sigma$, the transition moves to $(\sigma+\delta)/(1+\delta\sigma)$, and exact nonnegative rank enters at the noise floor (Theorem~\ref{th:floor}).

These distinctions can change the ordering of two heads. Take
\begin{equation}\label{eq:heads}
 A=\frac1{100}\begin{pmatrix}94&5&1\\5&94&1\end{pmatrix},\quad
 B=\frac12\begin{pmatrix}1-\xi&\xi&1\\\xi&1-\xi&1\end{pmatrix},\quad
                 \xi=10^{-5}.
\end{equation}
Both have rank two and are realizable by a scalar query and slot biases. Indeed any two positive rows $p,q$ arise at requests $0,1$ with offsets $\log p_j$ and slopes $\log(q_j/p_j)$. Their capacity prices are about $1.629$ and $1.414$, their common-information prices below $1.92$ and above $1.96$, and their output-entropy prices about $2.101$ and $2.828$, respectively. Requiring linearity reverses which head is cheaper in the left column of Table~\ref{tab:summary}. In the continuous class a large late correction also reverses the order. Section~\ref{app:ordering} gives the estimates.

\subsection{What if part of the request is known early?}

A reader may describe the nominal request to the writer before the first value arrives. It has at most $kR$ nats and knows nothing about the values. The writer can then tailor its representation to the description. A preview of the entire request reduces the nominal problem to one sum. Is partial disclosure enough to remove the cost of linearity?

Only the number of possible descriptions is charged against the preview budget. Memory is measured by the largest width or bit count across descriptions. Later corrections are unknown when the description is sent.

Section~\ref{sec:preview} shows that each rate becomes a conditional optimization over just one address coordinate. For nominal reads at sufficiently small common noise, Corollary~\ref{cor:strict} gives a strict separation for every positive matrix with at least two distinct rows whenever $R$ is below the rate needed to specify those rows. The proof must account for descriptions that correlate all $k$ coordinates. For the converse we work with a common part of two probability laws and keep the preview together with the past requests and tokens. For the construction we group requests by conditional empirical distributions. We also derive the optimal division of a preview budget across different matrices. This is a single message before writing. It gives no converse for a conversation in which the writer can first describe the value array to the reader.

\subsection{Relation to earlier work}

\citet[Theorems~8 and~10, Corollary~13]{lapierre} studies sketches of the query for a fixed softmax bank. For a signed-axis family with $r\ge2$ active pairs, LaPierre determines the minimax coordinate error on the unit ball for sketches into $\R^{r-1}$ continuous on the sphere. With the numbers of active and inactive pairs fixed, the ratio of the optimal linear error to the optimal continuous error tends to $r/2$ as the key scale grows. Here the writer encodes an arbitrary array of values. The preview budget limits how much the writer can learn about the request before seeing those values.

Linear attention and kernel methods can retain a state linear in the values \citep{linear,performer}. For a fixed attention matrix, unrestricted approximation rank in maximum row $\ell_1$ error captures uniform approximation by low-rank matrices on bounded values \citep{sui}. Feature-rank lower bounds also arise for normalized nonnegative kernels \citep{opazo}. Here the writer can use all keys and arbitrary signed coefficients. Even a nonlinear readout must pay for coefficient size when the retained state is perturbed. In the absence of noise we make no claim of a separation from ill-conditioned linear writes.

Streaming attention and query-oblivious coresets have distinct restrictions on the retained data and the query domain \citep{chen,cohen}. He and Yu \citep{he,he2} study continuous state and the information needed to distinguish attention histories after appending further tokens. In our problem the bank and arrival order are public and answers are requested at the end. We count only state retained between arrivals with a free clock. Transition workspace, arithmetic time and public coefficients are free. Query-dependent reading and adaptive precision after storage \citep{read,readkv} address another resource. We allow the reader to inspect the entire stored state, and vary how much request information is available \emph{before} storage.

Noisy nonlinear information can outperform linear measurements in approximation problems \citep{noisy}. Our finite criterion concerns one nonadaptive continuous measurement, bounded additive noise and simultaneous approximation of the image of a cube under a stochastic matrix. For growing products we use terminal embeddings \citep{terminal} and a finite-blocklength comparison between coding and simulation \citep{cao}. The exponential strong converse for common information in total variation is due to Yu and Tan \citep[Theorem~2(iii)]{yutan}. Their correction \citep{correction} concerns R\'enyi orders above one. Section~\ref{app:linear} explains the reduction to their uniform common index after the signed measurements have been controlled.

The connection between common information and nonnegative rank predates these storage questions. Braun and Pokutta \citep{bp} use conditional common information for nonnegative rank lower bounds. Braun, Jain, Lee and Pokutta \citep{bjlp} prove tensor additivity and characterize amortized nonnegative rank with small $\ell_1$ perturbations of a joint law. Here a signed approximation can have substantial cancellation. Even after taking absolute values and normalizing, the resulting product mixture may have only subexponentially small overlap with the target law. The converse must still recover the full rate, and the construction must work uniformly over requests.

The channel simulation literature distinguishes whether the sender also sees the sampled output \citep{crst,cuff}. A request preview has a different direction and content. Our conditional rates use classical helper, bottleneck and common information quantities \citep{wak,bottle,cond}. The helper converse also recovers two of our lower bounds once we construct small lists from storage constraints \citep{oohama}. Section~\ref{sec:helper-reduction} gives this reduction and explains the remaining problem for signed linear storage.

\section{One noisy coordinate}\label{sec:finite}

This section gives exact finite tests. Write $\mathcal P$ for a nonempty finite set of probability rows on $n$ tokens. The value vector $v$ ranges over $[-1,1]^n$. A writer stores one scalar $f(v)\in[-1,1]$ before the request. The reader gets a row $p\in\mathcal P$ and any number within $\sigma$ of $f(v)$, where $0<\sigma<1$. The error is the supremum absolute deviation from $p^\top v$. Write $e_{\rm cont}$ and $e_{\rm lin}$ for the infimal errors for continuous and linear $f$, respectively. Both allow arbitrary readers.

\subsection{The longest sequence of conflicting requests}

A pair $v,w$ with $p^\top(w-v)>2\eps$ for some $p$ must receive well-separated states. The key observation is that a continuous writer has to order all such pairs the same way, even when different requests certify the separation. This makes the one-coordinate problem a finite path calculation.

\begin{theorem}[One-coordinate criterion]\label{th:chain}
Put $L=\lceil1/\sigma\rceil$. Then
\begin{equation}\label{eq:pathprice}
 e_{\rm cont}=\frac12
      \max_{v_0,\ldots,v_L\in[-1,1]^n}
         \min_{1\le i\le L}\ \max_{p\in\mathcal P}p^\top(v_i-v_{i-1}).
\end{equation}
At a fixed threshold the comparison can be evaluated by $L$ rounds of fractional knapsack problems, one for each ordered pair of requests per round.
\end{theorem}

\begin{proof}
For each $p$ the strict separation set $\{(v,w):p^\top(w-v)>2\eps\}$ is convex. For $\eps<1$ all these sets contain $(-{\bf1},{\bf1})$. On the union the continuous difference $f(w)-f(v)$ must have absolute value greater than $2\sigma$, since otherwise the same corrupted state could occur for both inputs. Orient $f$ to make the difference positive. The sign is common since the segments to the constant pair remain in the union. Along a path whose every step has such a witness the increases add. There cannot be $L$ steps, since $2\sigma L\ge2$.

Let $e$ denote the right side of \eqref{eq:pathprice}, and take $\eps>e$. Choose a continuous nondecreasing ramp $\psi$ which is zero through $2e$ and one from $2\eps$ on, linear between. Set $r_0(v)=1$ and
\[
 r_i(w)=\max_{v\in[-1,1]^n}
    \min\left\{r_{i-1}(v),\ \psi\left(\max_{p\in\mathcal P}p^\top(w-v)\right)\right\}.
\]
Each function is continuous by compactness. A positive value of $r_L$ would give a path with all increments strictly greater than $2e$. Thus $r_L=0$. At a separating pair $r_i(w)\ge r_{i-1}(v)$ for $1\le i\le L$. Therefore
\[
                f(v)=-1+\frac{2}{L-1}\sum_{i=1}^{L-1}r_i(v)
\]
has difference at least $2/(L-1)>2\sigma$. Given any observation, the feasible values of each requested mean now have diameter at most $2\eps$. Return the midpoint of their range. This proves the equality of infima.

For computation let $d_0(p)=-1$ and let $d_i(q)$ be the smallest $q^\top w$ attainable at the end of $i$ steps of size at least $2u$. The reachable sets are compact. With an infeasible minimum interpreted as infinity,
\[
           d_i(q)=\min_{p\in\mathcal P}\ \min_{\substack{|w_j|\le1\\
                     p^\top w\ge d_{i-1}(p)+2u}} q^\top w .
\]
Indeed one may choose a predecessor minimizing the very row used for that step. Start all coordinates at $-1$ and increase them in order of increasing $q_j/p_j$ among positive $p_j$, stopping at the required threshold. Moving mass from a higher to a lower ratio proves optimality. A path exists exactly when $d_L$ is finite, deciding $e_{\rm cont}\ge u$. This decision separates the infimum from a target with strict slack.
\end{proof}

\subsection{What the best linear write can do}

For any number of state coordinates let the write be $Mv$ with rows of $\ell_1$ norm at most one. Consider a given probability row $p$ and fixed $M$. The best possible error, including nonlinear readout, is
\begin{equation}\label{eq:lp}
                \min_b \big(\|p^\top-b^\top M\|_1+\sigma\|b\|_1\big).
\end{equation}
The linear readout $z\mapsto b^\top z$ attains the bound at any minimizer by the triangle inequality. Conversely if $\|Mv\|_\infty\le\sigma$, a reader observing zero cannot distinguish $v$ from $-v$. Maximize $p^\top v$ under that constraint and $\|v\|_\infty\le1$. The dual program is exactly \eqref{eq:lp}.

\begin{proposition}[Two requests]\label{prop:linear}
For rows $p,q$ put $\rho(t)=\|tp-(1-t)q\|_1$. Then
\begin{equation}\label{eq:lin}
 e_{\rm lin}=\min_{0\le t\le1}
       \left(1-\frac{(1-\sigma)(1-\rho(t))}{1+\sigma|2t-1|}\right).
\end{equation}
It suffices to check $1/2$ and $q_j/(p_j+q_j)$ for every nonzero denominator.
\end{proposition}

\begin{proof}
By \eqref{eq:lp}, taking absolute values of the memory row and both scalar coefficients can only improve the approximation. Scale the row up to a probability vector $m$, decreasing the coefficients accordingly. At error less than one the coefficients must both be positive. Denote their reciprocals by $tT,(1-t)T$, interchanging the rows if necessary to make $t\ge1/2$. The two residual constraints for error $e$ are
\[
    \|tTp-m\|_1+\sigma\le e tT,\qquad
    \|(1-t)Tq-m\|_1+\sigma\le e(1-t)T .
\]
Addition gives $e\ge\rho(t)+2\sigma/T$. The first constraint by total mass also gives $e\ge1-(1-\sigma)/(tT)$. One bound decreases and the other increases with $T$. For $\rho(t)<1$ they meet at
\[
           T=\frac{2\sigma+(1-\sigma)/t}{1-\rho(t)} .
\]
There is a probability vector between the entrywise minimum of the two scaled rows and $tTp$, since the former has mass $T(1-\rho(t))/2\le1$ and the latter has mass $tT\ge1$. Such an $m$ attains both bounds by equality in the triangle inequality and in the total mass bound. This yields \eqref{eq:lin}, including the trivial error one when the supports are disjoint. On each interval between the stated breakpoints the expression is a ratio of affine functions with positive denominator, so a minimum occurs at an endpoint.
\end{proof}

\subsection{A write that spends precision where the query matters}

Consider two rows,
\[
     p=\tfrac12(1+a,1-a), \qquad q=\tfrac12(1-a,1+a),
                    \qquad 0<a<1 .
\]
Write $v=(c+d,c-d)$ with $|d|\le1-|c|$. The possible answers at fixed mean $c$ lie between $c-a(1-|c|)$ and $c+a(1-|c|)$. Near zero the unknown query can already cost $a$. Near either endpoint there is more room to tolerate an error in $c$. A linear code for the mean cannot make use of this varying allowance. At zero noise the average attains error $a$. Every continuous scalar identifies a pair of antipodes on the boundary of the square by the intermediate value theorem applied to $f(v)-f(-v)$. The larger absolute answer there is $|c|+a|d|\ge a$.

\begin{corollary}[Unequal intervals]\label{cor:intervals}
If $L=2s$ is even,
\[
 e_{\rm cont}=\frac{a}{1-\big((1-a)/(1+a)\big)^s},
                     \qquad e_{\rm lin}=a+\sigma(1-a).
\]
At $\sigma=1/(2s)$ a continuous scalar attains the infimum. At $a=.06$ and $\sigma=1/16$ these are approximately $0.0971583$ and exactly $0.11875$. To error $0.1$ a single continuous scalar suffices and a linear writer needs two. Storing both requested means suffices with two.
\end{corollary}

\begin{proof}
In \eqref{eq:lin}, $\rho(t)=\max(a,|2t-1|)$, minimized at $1/2$ with the smallest denominator. For a fixed sequence $c_i$ the largest increments in \eqref{eq:pathprice} can be realized simultaneously by alternating $d_i=\pm(1-|c_i|)$. They equal
\[
        c_i-a|c_i|-(c_{i-1}+a|c_{i-1}|)+2a .
\]
For a target $u>a$ start with $c_0=-1$ and take the least possible next $c_i$ by setting each increment equal to $2u$. This is optimal since both maps $c\mapsto c\pm a|c|$ are strictly increasing. Set $c_s=0$ and on the positive side iterate
\[
                 c_{i+1}=\frac{1+a}{1-a}c_i+\frac{2(u-a)}{1-a}.
\]
Requiring $c_{2s}=1$ gives the stated $u$. Reflection supplies the negative side. Any larger target would force the last value above one.

For $\sigma=1/(2s)$ the optimal error $u$ can be attained without slack. Put $b=a/(u-a)$ and write
\[
        f(c)=\operatorname{sgn}(c)
             \frac{\log(1+b|c|)}{\log(1+b)} .
\]
For $c\le d$ compatible with the same observation we have $f(d)-f(c)\le1/s$. Put $T=(1+b)^{1/s}=(1+a)/(1-a)$. If the signs agree, the larger of $1+b|d|,1+b|c|$ is at most $T$ times the smaller. Rearranging yields
\[
             d-c\le 2(u-a)+a(|c|+|d|).
\]
If the signs differ, the product of these two numbers is at most $T$, hence $1+b(d-c)\le T$, giving the same bound. Including both possible deviations about the means leaves a range of length at most $2u$ for each answer. The midpoint rule works.
\end{proof}

\subsection{Four independently variable values}\label{sec:two}

Here and in Corollary~\ref{cor:repeat} take $a=3/50$, $\sigma=1/16$, $\eps=1/10$ and no logit correction. Use signs for the input and output letters, so the row for $x$ assigns probability $(1+axy)/2$ to $y$. Write $D_k,L_k$ for the minimum continuous and linear dimensions on $k$ copies at this precision.

\begin{proposition}\label{prop:two}
We have $(D_1,L_1)=(1,2)$, $(D_2,L_2)=(2,3)$, and $L_k\ge k+1$ for all $k\ge1$. The constructions admit one pass in any fixed order, with exact transitions.
\end{proposition}

\begin{proof}
\lead{Two scalar writes.}
Corollary~\ref{cor:intervals} handles one copy. Here is a rational alternative to the logarithmic transformation at these parameters. Use $f(c)=8c/(5+3|c|)$. For $c\le d$,
\[
 f(d)-f(c)\ge\frac{40(d-c)}{(5+3|c|)(5+3|d|)}
\]
since $c|d|\le d|c|$. If the left side is at most $1/8$ then $d-c\le .08+.06(|c|+|d|)$. Indeed for $s=|c|+|d|$ the difference after clearing the common denominator $320$ is
\[
 .6+4.2s-9|cd|=.3(2-s)(1+7.5s)+\tfrac94(|c|-|d|)^2\ge0.
\]
Adding the two possible deviations about the means gives diameter at most $.2$. For example the reader can return the supremum of the feasible answers minus $.1$ at every feasible observation.

On two copies, for each of the two first requests average the values in the first index with its weights. This gives two values in $[-1,1]$, one per second index. Apply the scalar scheme to this pair. The writer need only accumulate the mean of the pair for each first request and transform the two accumulated coordinates at the end.

\lead{One scalar cannot do both jobs.}
In token order $++,+-,-+,--$ set
\[
 v_i=(c_i+d_i,t_i,t_i,c_i-d_i),\qquad d_i=(-1)^i(1-|c_i|),\qquad 0\le i\le16,
\]
where
\[
 (c_0,\ldots,c_{16})=(-1,-.63,-.30,\underbrace{0,\ldots,0}_{11},.30,.63,1),
 \qquad t_i=\max(-1,\min(1,(i-8)/5)).
\]
At step $i=1,\ldots,16$ use the request with both signs $(-1)^i$. Its increase is
\[
 .5018(c_i-c_{i-1})+.4982(t_i-t_{i-1})+.06(2-|c_i|-|c_{i-1}|).
\]
The first three increases are $.207866$, $.229794$, $.25254$, respectively. The middle ten are $.21964$ and the last three reverse the first three. Each exceeds $.2$, so Theorem~\ref{th:chain} excludes a continuous scalar.

\lead{A lower bound for signed measurements.}
A linear writer $M$ of dimension at most $k$ kills a nonzero combination $v(y)=c+\sum_i b_i y_i$ of the constant and the first $k$ sign functions. Scale and orient so $c\ge0$ and $c+\sum_i|b_i|=1$. This puts $v$ in the cube. Choosing the signs of the request to match the coefficients gives mean $c+a\sum_i|b_i|\ge a$. Set $w=\sigma{\bf1}+(1-\sigma)v$. Since $\|M{\bf1}\|_\infty\le1$, the reader can see zero on both $w$ and $-w$. Its error must be at least $\sigma+(1-\sigma)a=.11875$ on one of them.

\lead{Three positive summaries.}
Take the vertices $r=(-1,-1),(3,-1),(-1,3)$ and store averages with rows
\[
    m_r(y)=\tfrac14(1+a(r_1y_1+r_2y_2)).
\]
These are probabilities. For request $x$, mix them with weights $1-t-u,t,u$ where $t=(1+x_1)/4$, $u=(1+x_2)/4$. This reproduces the product row except for $a^2x_1x_2y_1y_2/4$. The total error is at most $\sigma+a^2=.0661$.
\end{proof}

\section{Composing independent address coordinates}

We now let the number of requests grow, with no bound on state dimension. Fix a finite $m$ by $n$ row-stochastic matrix $A$. A row $p$ of $A^{\otimes k}$ has entries $p(y_1,\ldots,y_k)=\prod_{j=1}^k A_{x_jy_j}$ for a tuple of requests $x$. Each of the $n^k$ values is independently variable in $[-1,1]$. A later correction multiplies the probabilities by factors $f_y\in[1-\delta,1+\delta]$ and normalizes, giving $P_y=p_y f_y/(\sum_z p_z f_z)$. Equivalently the additive changes to the log weights have range at most $h$ where $\delta=\tanh(h/2)$. The correction need not factor. A reader who knows $x$ and $f$ must return $P^\top v$ up to absolute error $\eps$ for every $x,f,v$. There is no charge for the correction itself. Its description can be very large.

\begin{theorem}[Unrestricted storage]\label{th:product}
Let $B_k$ be the minimum deterministic number of bits or the minimum real dimension of a continuous state, with no storage noise. Use either one message or a one-pass state updated in a given order. For $0<\eps\le1/8$ and $0\le\delta\le1/8$,
\[
       \lim_{k\to\infty} k^{-1}\log B_k=
   \begin{cases}
        C(A)=\max_{P_X} I(X;Y), &\eps>\delta,\\
        E(A)=\max_{P_X} H(Y), &\eps<\delta .
   \end{cases}
\]
The limits use natural logarithms. The second terms of order $\sqrt{k}$ in $\log B_k$ are given in Section~\ref{app:product}.
\end{theorem}

We will need two elementary facts. The first explains the shift in the allowable nominal error. The second converts a collection of independently readable groups into a lower bound.

\subsection{Amplification of a small signal}\label{app:anchors}
Write $g(u)=(u+\delta)/(1+\delta u)$. For $u=p^\top v$,
\begin{equation}\label{eq:tilt}
 P^\top v\le g(u),\qquad
 P^\top v=g(u)-\frac{\delta\sum_y p_y(1-v_y^2)}{1+\delta u}
                                \quad\text{when } f_y=1+\delta v_y .
\end{equation}
For the inequality split each atom into two signs of conditional mean $v_y$, initially keeping the same multiplier. The corrected average can only increase by assigning the high multiplier to positive signs and the low one to negative signs. The identity is by substitution. For $\eps>\delta$ set $a=(\eps-\delta)/(1-\eps\delta)$. If $|\widehat u-u|\le a$, concavity gives
\[
       P^\top v\le g(a)+g'(a)(u-a)\le\eps+g'(a)\widehat u .
\]
Applying the same inequality with negative values and estimate shows that $g'(a)\widehat u$ suffices. This works for an arbitrary nominal approximation scheme, independent of how the writer stores $v$.

\subsection{Two obstructions to compression}
\begin{lemma}\label{lem:antipodal}
Suppose the writer can be given values depending linearly on a vector $z\in[-1,1]^b$, always within the allowed value range. If every $z$ with $\|z\|_\infty=1$ gives some answer of absolute value greater than $\eps$, continuous state dimension is at least $b$. If $b$ arbitrary signs can be read separately, with probability at least $.9$ per input and chosen sign, the bit cost is at least $(1-h_2(.1))b$, where $h_2$ is binary entropy in bits.
\end{lemma}
\begin{proof}
Radially parameterize the cube boundary by the sphere and apply Borsuk--Ulam \citep{borsuk}. An antipodal pair with the same state would force two opposite answers of magnitude above $\eps$ at the same request. For bits take independent uniform signs. Conditional on the message and all public randomness, the conditional entropy of each sign is at most $h_2(.1)$ by the binary error bound. Sum and use subadditivity. Public randomness independent of the signs carries no information by itself.
\end{proof}

\section{A fixed read matrix as a channel}\label{app:channel}

We first bound the cost of a single public matrix. The relevant information channel runs from the request to a random token sampled according to the attention weights. The writer in the storage problem runs in a different direction. It knows the values, sees no request and must make every conditional mean available.

Throughout this section $A$ is a public $m$ by $n$ row-stochastic matrix with arbitrary real probabilities. The values $v_j\in[-1,1]$ are unknown to the reader. A fixed-length message must let the reader approximate $(Av)_i$ within $\eps$ for any requested row $i$. Let $B_\eps$ be the minimum number of bits with deterministic encoding. Write $B_\eps^{\rm seq}$ for the minimum maximum number of bits of a deterministic state when the coordinates arrive one at a time in a prescribed order with a free clock. The answer is required at the end. In fact the upper bound below also supports all partial sums with the \emph{same coefficients}, without prefix renormalization. All local computation is free and the protocol may depend on $A$. Use $W_\eps,W_\eps^{\rm seq}$ for analogous numbers of real coordinates with continuous encoding or continuous transitions. For bits the lower bound allows randomization with success at least $0.9$ separately for every input and request.

\subsection{The one-use estimate}\label{app:oneuse}

For $0\le\eta<1$ define
\begin{equation}\label{eq:envelope}
 S_\eta(A)=\min_{a_j\ge0}
    \left\{\sum_j a_j:\ \sum_j(A_{ij}-a_j)_+\le\eta\quad(1\le i\le m)\right\}.
\end{equation}
In particular $S_0=\sum_j\max_i A_{ij}$ is the exponential of maximal leakage with full input support \citep{issa}. The smoothed version is closely related to the smooth channel max-information of \citet{cao}. Indeed, on imposing $\sum a_j\ge1$, one can distribute the missing mass of the clipped row within the unused caps to form a stochastic row at total variation distance at most $\eta$. Conversely a dominated stochastic row at that distance implies the clipping inequalities. Thus adding this constraint replaces $S_\eta$ by $\max(1,S_\eta)$.

\lead{From simulation to an envelope.}
The converse bound for shared-randomness simulation in \citet[Theorem~4, Eq.~(55)]{cao} has a useful direct interpretation here. Suppose a simulator uses a public random seed $S$ independent of the requested row and a message $l\in\{1,\ldots,D\}$. Given the seed and message, the decoder's output law $Q_{s,l}$ is independent of the request. Specify an arbitrary probability law for unused pairs. For every request the simulated row is dominated coordinatewise by
\[
                 a_j=\E_S\sum_{l=1}^D Q_{S,l}(j),
                 \qquad \sum_j a_j=D.
\]
Indeed the conditional message probabilities are at most one. If the worst row error in total variation is at most $\eta$, then $\sum_j(A_{ij}-a_j)_+\le\eta$ for each $i$. Averaging out the seed thus gives a deterministic envelope. To store values one must still turn that envelope into a single description of $v$ that works simultaneously for all rows. The next theorem does so, including when only a state passed between arrivals is available.

\begin{theorem}[Storage and a common envelope]\label{th:oneuse}
For $0<\lambda<\min(\eps,1-\eps)/2$, $0<\eps<1$, set $d_0=1+\lceil\log_2 n\rceil$. There are universal constants $c,C>0$ such that
\begin{align}
 c\lambda S_{\eps+\lambda}(A)
 &\le B_\eps(A)\le B_\eps^{\rm seq}(A)\nonumber\\
 &\le C \max\{1,S_{\eps-\lambda}(A)\}
     \lambda^{-2} d_0^3 \log(2m)\log(2n/\lambda).
                                                        \label{eq:oneuse}
\end{align}
The same inequalities hold for $W_\eps,W_\eps^{\rm seq}$ without the last logarithmic factor. For either offline upper bound the factor $d_0^3$ can be omitted.
\end{theorem}

\begin{proof}
\lead{Disjoint value assignments from the dual.}
The constraint for row $i$ in \eqref{eq:envelope} is equivalent to $\sum_{j\in E}a_j\ge A_i(E)-\eta$ for every subset $E$ of the columns. Its linear program dual maximizes
\[
                \sum_{i,E} z_{iE}(A_i(E)-\eta)
               \quad\text{subject to}\quad
                 z_{iE}\ge0,\qquad
                 \sum_{i,E:\,j\in E} z_{iE}\le1\quad\text{for each }j.
\]
Take an optimal solution at $\eta=\eps+\lambda$, omitting all terms with nonpositive payoff. Then $z_{iE}\le1$. Select each pair independently with probability $c_0\lambda z_{iE}$. Conditional on selecting one, the expected $A_i$ mass of the union of the other selected sets is at most $c_0\lambda$ by the constraints and a union bound. With probability at least $1-4c_0$ it is at most $\lambda/4$. Keep only pairs satisfying this last property. For a sufficiently small constant $c_0$ some outcome keeps at least $c\lambda S_{\eps+\lambda}$ pairs, since each payoff is at most one.

Make the sets disjoint by deleting overlaps. For each surviving row its own assigned set has mass greater than $\eps+3\lambda/4$, the union of the others has mass at most $\lambda/4$. In particular the rows are distinct. Assign an independent sign to each surviving set and zero elsewhere. A read with error $\eps$ recovers the requested sign. The deterministic bit bound follows by counting, and the randomized version by the sign bound of Lemma~\ref{lem:antipodal}. For continuous dimension let the set values vary independently on $[-1,1]$. Their minimum gain exceeds $\eps$, so Lemma~\ref{lem:antipodal} applies.

\lead{Compressing a vector against a public list.}
We give one construction for a continuous real state and a discrete state. The main ingredient is the terminal embedding result of \citet[Section 3.1 and Lemma 3.1]{terminal}. For a list $u_1,\ldots,u_m$ in a Euclidean unit ball and $0<t<1$, one can replace them by public vectors $u'_i$ in the unit ball of dimension
\[
                           D=O(t^{-2}\log(2m))
\]
so that a \emph{continuous} map $x\mapsto x'$ of the original unit ball into that ball satisfies
\begin{equation}\label{eq:term}
           |\langle u_i,x\rangle-\langle u'_i,x'\rangle|\le t/2
                                  \qquad\text{for every }i,x .
\end{equation}
Indeed apply their result at distortion $t/8$ to the signed normalized list, ignoring zeros. Their linear images of $u_i$ have norm at most $1+t/8$ and for each $x$ there is a vector of norm at most one reproducing all the inner products to $t/8$. Divide the images of $u_i$ by $1+t/8$ at a further cost at most $t/8$. Each chosen vector still works to $t/2$ on a neighborhood of $x$. Take a finite subcover and average those vectors with a continuous partition of unity, for example normalizing distances to the complements. For related continuity results see \citet{termcont}. Here slack permits this elementary argument. In the discrete case replace $x'$ by a nearest point of a $t/2$-net in the ball. This raises the error to at most $t$ and uses $O(D\log(2/t))$ bits by volume packing.

\lead{Why the compressed states can be merged.}
Take an optimal envelope at $\eta=\eps-\lambda$, increasing its mass to $S=\max\{1,S_{\eps-\lambda}\}$ if necessary. Write $c_{ij}=\min(A_{ij},a_j)$. Clipping to this matrix costs at most $\eps-\lambda$. For a block $L$ of positions put
\[
            s_L=\sum_{j\in L}a_j,\qquad p_{iL}=\sum_{j\in L}c_{ij}.
\]
Represent the block by one vector $x_L$ of norm at most $\sqrt{s_L}$ and a public list of vectors $u_{iL}$ of norms at most $\sqrt{p_{iL}}$. Their inner products estimate the clipped block sums. At a leaf take $x_L=\sqrt{a_j}v_j$ and $u_{iL}=c_{ij}/\sqrt{a_j}$, using zero for a zero denominator. Concatenate two child representations. Their inner products add, and both squared norm bounds add exactly. Normalize the concatenations by the new bounds, apply \eqref{eq:term} with
\[
                             t=\lambda/(2d_0\sqrt S)
\]
and restore the scales. Handle zeros by zero vectors. The new error at this step is at most $t\sqrt{s_L p_{iL}}$, including possible quantization. Thus at any one depth in a dyadic tree the added errors on disjoint blocks sum to at most $t\sqrt S$ per row, by Cauchy--Schwarz. The stored vectors remain in their prescribed balls throughout. For discrete leaves apply the same compression with quantization. Pad with zero leaves to the next power of two. All levels together cost at most $\lambda/2$. For partial sums use the forest of completed blocks.

The transition uses only child states and public data. Every transformed list is fixed before seeing any values, including the transformations at higher nodes. A sequential writer keeps at most $d_0$ vectors of dimension $O(Sd_0^2\lambda^{-2}\log(2m))$. Here $S\le n$, so the extra cost in bits per coordinate is $O(\log(2n/\lambda))$. With no streaming requirement a single application to all the concatenated leaves, taking $d_0=1$ in the construction, suffices. This proves the upper bounds with a linear decoder of the real state. No arithmetic efficiency is asserted.
\end{proof}

\subsection{The tensor-power price}\label{app:power}

Let $N_a(A)$ be the largest code size on this discrete channel with average error at most $a$ under equiprobable messages. We relate \eqref{eq:oneuse} to standard channel coding with the \emph{complementary} error. For $0<\lambda<\min(\eta,1-\eta)$,
\begin{equation}\label{eq:compare}
        \lambda N_{1-\eta-\lambda}(A)
             \le S_\eta(A)\le C\lambda^{-1}N_{1-\eta+\lambda}(A).
\end{equation}
For the left bound use a deterministic code, which suffices by fixing the randomness. Its disjoint decoding sets have average successful mass at least $\eta+\lambda$ in the chosen rows. Subtracting the clipping loss and summing below the common envelope gives the bound. For the other side repeat the dual selection at $\eta$, removing at most $\lambda/4$ mass from each chosen set. It gives a channel code with success at least $\eta-\lambda$. If several pairs use the same row they can still be regarded as different messages using that same input, with disjoint decoding sets. Alternatively in the range $\eta>\lambda$ used here, two selected good pairs cannot share a row since each set initially has mass above $\eta$. These inequalities are a version of the coding and simulation comparisons of \citet{cao}. The additional requirement in \eqref{eq:oneuse} is that the interference from \emph{all other} sets must be small enough to read arbitrary signs, and the reverse construction must store the list before the request.

Write $C(A)=\max_{P_X}I(X;Y)$ for Shannon capacity in nats, where $Y$ has conditional laws $A_{i\cdot}$ given $X=i$. For fixed $0<\eps<1/2$, the classical discrete memoryless channel coding expansion (see \citet[Eq.~(91)]{cao}) gives
\begin{equation}\label{eq:price}
       \log B_\eps(A^{\otimes k})=
       k C(A)+\sqrt{k V_{\max}(A)}\,\Phi^{-1}(1-\eps)+o(\sqrt k).
\end{equation}
The same expansion holds for $W_\eps$, $W_\eps^{\rm seq}$, $B_\eps^{\rm seq}$ and randomized bit protocols with separate success probability $0.9$. Here $\Phi$ is the standard normal distribution function and $V_{\max}$ is the maximum variance of the information density $\log(A_{XY}/P_Y(Y))$ over capacity-achieving input laws. To verify the deduction, take fixed sufficiently small $\lambda$ in \eqref{eq:oneuse} and \eqref{eq:compare}. On the product problem the extra factors cost only $O_\lambda(\log(k+1))$ in log bits. The lower and upper coding errors are $1-\eps-2\lambda$ and $1-\eps+2\lambda$. Both exceed $1/2$. Apply the fixed-error expansion, subtract $kC$, divide by $\sqrt k$, and let $\lambda$ decrease to zero. This avoids any uniformity assumption in the coding remainder. In particular the $k$th root of the number of stored bits tends to $e^{C(A)}$.

The tensor product here has $n^k$ independently variable scalar entries indexed by tuples. Its rows are product probabilities and may be obtained from the sum of the logits on a Cartesian product, with hard support restrictions allowed. One row produces a single requested mean of that whole array.
\subsection{Several prices on the same read}\label{app:prices}

The relevant local comparisons preserve the probability structure. Allow arbitrary stochastic maps before and after the channel, including mixtures of such procedures using a shared random seed independent of the input. A direct sum is a block diagonal channel with the branch specified at both ends. A product is the Kronecker product. A nonnegative quantity taking the value one on a trivial one-letter channel, monotone under these comparisons, additive on direct sums and multiplicative on products is a spectral point for this choice of operations. The comparison is weaker than allowing arbitrary invertible linear changes of basis. No classification of spectral points is needed.

For $1<\alpha<\infty$ the exponentials of R\'enyi capacities give examples,
\begin{equation}\label{eq:renyi}
  F_\alpha(A)=\left[\max_p \sum_j
                \left(\sum_i p_i A_{ij}^\alpha\right)^{1/\alpha}
                         \right]^{\alpha/(\alpha-1)}
\end{equation}
where $p$ ranges over probability vectors on requests. Include $F_1=e^{C(A)}$ and $F_\infty=S_0$. We record proofs of the elementary rules, without claiming novelty for them. For stronger notions of channel simulation see \citet{shariat}.

The bracket in \eqref{eq:renyi} is a sum of weighted norms before maximization. Preprocessing decreases it by Jensen's inequality, postprocessing by the triangle inequality. Convexity gives the shared-seed statement. On a product with joint input law $p_{ii'}$, for each first output $j$ use the nonnegative weights $q_{i'}=\sum_i p_{ii'} A_{ij}^\alpha$. Normalize by their sum and optimize the second output sum first. This bounds the bracket by the product of the two brackets. Independent maximizing inputs give equality. On a direct sum optimize the input mass $\lambda$ on the first block. The bracket is the maximum of $\lambda^{1/\alpha} a+(1-\lambda)^{1/\alpha} b'$ for the two brackets $a,b'$, which gives additivity after raising to the indicated power by H\"older's inequality. All prices are one on the trivial channel.

The endpoint at infinity follows by using uniform $p$ for the lower limit and the column maxima for the upper one. At one, differentiate the bracket before maximizing for fixed $p$. Its derivative at one is $I_p(X;Y)$ in nats. This expansion is uniform on the input simplex. In fact for a column of total input support probability $u=\sum_{i:A_{ij}>0}p_i$, the terms $\sum_i p_i A_{ij}^\alpha$ lie between $c_A u$ and $u$ on $[1,2]$, with their first two derivatives bounded by $C_A u$. The second derivative of the $1/\alpha$ power is bounded by $C'_A u^{1/2}(1+|\log u|^2)$, interpreted as zero at $u=0$. This proves the limit and the endpoint rules. Also $F_1\le F_\alpha\le F_\infty$. For the latter, put $b_j=\max_i A_{ij}$ and $s_j=\sum_i p_i A_{ij}$. Bound the bracket by $\sum_j b_j^{1-1/\alpha}s_j^{1/\alpha}$ and use H\"older. For the former take $q_j$ proportional to $(\sum_i p_i A_{ij}^\alpha)^{1/\alpha}$, omitting zero columns. Jensen applied to the exponential under $p_i A_{ij}$ gives
\[
      (\alpha-1)I_p(X;Y)
       \le (\alpha-1)\sum_{ij}p_i A_{ij}\log(A_{ij}/q_j)
       \le \log\sum_{ij}p_i A_{ij}^\alpha q_j^{1-\alpha}.
\]
The last sum is the bracket for $p$ to the power $\alpha$.

If the choice of branch is hidden and can depend on the request then
$A_{ij}=\sum_l\lambda_{il} A^{(l)}_{ij}$, with $\sum_l\lambda_{il}=1$. Simulate it by preprocessing into the labeled direct sum and discarding the label at the output. This gives
\[
              F_\alpha(A)\le \sum_l F_\alpha(A^{(l)}).
\]
If $\lambda$ is independent of the request, convexity gives the stronger bound by the weighted average of the prices. For $F_1$ this also follows by disclosing the independent choice at the output and using the mutual information chain rule. In particular leakage of the branch can change the appropriate sum rule.

\section{Product reads with a late logit correction}\label{app:product}

We prove Theorem~\ref{th:product}. The input and output alphabets of the nominal channel $A$ are fixed and finite. Use $k$ independent factors, forming a single product distribution on token tuples at each request. The scalar value at every tuple can vary arbitrarily. The logit correction on the entire tuple has oscillation at most $h$ across the support of the requested row, with no product restriction. Equivalently its multipliers lie in $[1-\delta,1+\delta]$, $\delta=\tanh(h/2)$. A zero entry of a row stays zero. We count bits or continuous real coordinates in a deterministic summary valid to absolute error $\eps$ at all requests. Both the offline and the sequential models of Section~\ref{app:channel} give the same results below. For the upper bounds the matrix and the order of arrival are public and answers are requested after the full array has arrived.

Use nats for all logarithms and entropies, and write $B$ for any of the four costs (bits or continuous dimension, offline or sequential). Let $P_*$ be the distribution of largest entropy among all mixtures of the rows of $A$. Set
\[
 C=C(A),\qquad E=H(P_*),\qquad
 V_E=\operatorname{Var}_{Y\sim P_*}[-\log P_*(Y)] .
\]
Ignore output symbols of zero probability under every row. Strict concavity makes $P_*$ unique, and each remaining symbol has positive probability under it by the infinite right derivative of entropy at zero. In particular $C\le E$. Write $V_C=V_{\max}(A)$ as in \eqref{eq:price}. For $0<\eps\le1/8$, $0\le\delta\le1/8$ and $\eps\ne\delta$ we prove the refinement
\begin{align}
 \log B
    &= kC+\sqrt{kV_C}\,\Phi^{-1}(1-a)+o(\sqrt k),
       &a&=\frac{\eps-\delta}{1-\eps\delta} &&(\eps>\delta),\label{eq:largeeps}\\
 \log B
    &= kE+\sqrt{kV_E}\,\Phi^{-1}(1-a)+o(\sqrt k),
       &a&=\frac{\eps(1-\delta)}{\delta(1-\eps)} &&(\eps<\delta).\label{eq:smalleps}
\end{align}
In the first regime $0<a\le1/8$. In the second it may be anywhere in $(0,1)$. The proof of the first upper bound uses the channel coding expansion through Section~\ref{app:power}. The lower bounds below do not need the coding theorem.

\subsection{Two tests on a message cell}\label{app:cell}

Any two arrays of signs in the same message cell have half-difference $u$ with entries in $\{-1,0,1\}$. For a nominal probability row $p$ orient $u$ so that $\mu=p^\top u\ge0$, and let $d=p^\top |u|$ be their weighted Hamming distance. Using multipliers $1+\delta u$ and \eqref{eq:tilt} gives the necessary inequality
\begin{equation}\label{eq:cell}
                  g(\mu)-\frac{\delta(1-d)}{1+\delta\mu}\le\eps .
\end{equation}
Alternatively use $1+\delta$ where $u=1$ and $1-\delta$ everywhere else. The resulting half-difference of answers is
\[
       \frac{\mu+\delta d}{1-\delta+\delta(d+\mu)}
               \ge \frac{\delta d}{1-\delta+\delta d}.
\]
It follows that for $\eps<\delta$ every cell has weighted Hamming diameter at most $a$ of \eqref{eq:smalleps} for \emph{each} nominal row, hence for each mixture of rows.

We will use the following simple concentration argument. If a subset $S$ of a cube of fair signs has probability at least $e^{-b_0}$, and the coordinate weights $w_j\ge0$ have $\sum_j w_j^2=D_2$, there are two points in $S$ that agree on weight at most $\sqrt{2 b_0 D_2}$. Indeed let $f$ be the weighted Hamming distance to $S$. Changing one coordinate changes $f$ by at most its weight. The bounded differences inequality gives either one-sided tail at distance $t$ from the mean at most $e^{-2t^2/D_2}$, by exposing the independent signs and applying the bounded exponential moment estimate to their conditional mean increments. Since $f$ vanishes on $S$, its mean is at most $\sqrt{b_0 D_2/2}$. The reflected set $-S$ has the same measure, so some point of $-S$ has $f$ at most twice this bound, using a limit from larger thresholds. This gives the claim, including the trivial zero-weight case.

\lead{The analogous test for real states.}
For a continuous writer of width $r$, we will force a collision between $v$ and $-v$. At such a collision every corrected row must have absolute inner product at most $\eps$ with $v$. For a nominal row $p$, write $s_\pm=p\{v=\pm1\}$ and $s=s_++s_-$. Put the high multiplier on $\{v=1\}$ and the low multiplier elsewhere, and test the positive answer. Test the negative answer with the high multiplier on $\{v=-1\}$. Adding the two inequalities cancels the unrestricted nominal mean and gives
\[
                    \delta s\le\eps(1-\delta+\delta s).
\]
Thus $s\le a$ when $\eps<\delta$, again for each mixture of rows. For $\eps>\delta$ we will use \eqref{eq:tilt} directly.

We can arrange a collision with at most $r$ unsaturated coordinates. On the unit sphere of coefficients of univariate polynomials of degree at most $r$, evaluate the polynomial at distinct ordered nodes, multiply by a sufficiently large common constant and clip to $[-1,1]$. No $r+1$ evaluations vanish simultaneously. Compactness makes all but at most $r$ coordinates saturated everywhere. This map is odd and continuous, so the composition with the writer identifies an antipodal pair by Borsuk--Ulam. We can also repeat coordinates or multiply them by fixed signs.

\subsection{When the correction dominates the tolerance}\label{app:output}

\lead{A lower bound by source coding.}
The distribution $P_*^{\otimes k}$ is a mixture of the nominal product rows. Under it let $\mathcal T$ be the set of atoms of mass at most $\exp(-kE-z\sqrt k)$, where $z<\sqrt{V_E}\Phi^{-1}(1-a)$. Its mass exceeds $a$ by a fixed margin for all sufficiently large $k$ by the central limit theorem for the sum of the surprisals. If $V_E=0$, use $z<0$ and the mass is one. Take a largest message cell in the whole sign cube, of probability at least $2^{-B}$. In the preceding concentration argument put zero weights outside $\mathcal T$ and use the product probabilities inside. We have $D_2\le\exp(-kE-z\sqrt k)$. Since the two points may differ on at most mass $a$, they must agree on at least a fixed positive mass in $\mathcal T$. Therefore
$B\gtrsim_z\exp(kE+z\sqrt k)$. For continuous states use the polynomial collision. Its saturated mass within $\mathcal T$ is at least the mass of $\mathcal T$ minus $B\exp(-kE-z\sqrt k)$. Since it must be at most $a$, the same bound follows. Let $z$ increase to the stated limit.

\lead{A common set covering the product rows.}
For $z>\sqrt{V_E}\Phi^{-1}(1-a)$ retain every output sequence whose empirical distribution $\widehat P$ satisfies
\begin{equation}\label{eq:types}
                         H(\widehat P)\le E+z/\sqrt k .
\end{equation}
There are at most $(k+1)^n\exp(kE+z\sqrt k)$ such sequences, since each type class has size at most the exponential of $k$ times its entropy by evaluating its probability at its own type. We claim the omitted probability is at most $a-c_z$ uniformly over all input sequences for large $k$, with $c_z>0$.

To prove this take any subsequence of inputs with empirical law tending to $\pi$. Write $P_k$ for the average of the $k$ corresponding rows. If $\pi A\ne P_*$, the empirical output distribution converges in probability to $\pi A$, whose entropy is strictly smaller than $E$. Otherwise use the supporting plane inequality
\[
    H(\widehat P)\le H(P_k)+
                \sum_y (\widehat P(y)-P_k(y))(-\log P_k(y)).
\]
The first term is at most $E$. The centered sum on the right times $\sqrt k$ converges in distribution to a centered normal of variance
$\sum_i\pi_i\operatorname{Var}_{A_i}[-\log P_*(Y)]$
by the central limit theorem for uniformly bounded independent triangular arrays. At variance zero use convergence in probability to zero. For every row $i$ the expectation of $-\log P_*$ under $A_i$ is at most $E$ by differentiating entropy toward $A_i$. Its average under $\pi$ equals $E$, so every row used with positive limiting frequency has that same mean. The variance above is therefore exactly $V_E$ by total variance. The limiting upper tail is strictly below $a$, uniformly by the subsequence argument and compactness of the input simplex. This proves the claim.

\lead{Why the allowable omitted mass is exactly $a$.}
Store the retained values to small fixed absolute error, or exactly in the real model. In addition store a nominal summary of the omitted values, setting the others to zero, to small fixed accuracy at every nominal request. At a request the corrected denominator is known because both $A$ and the multipliers are given. Write $s$ for the omitted nominal mass and $D_0$ for the corresponding mass after multiplication, before dividing. In approximating the omitted numerator replace all its multipliers by a single endpoint $1\pm\delta$, choosing the endpoint of smaller total absolute error. Its contribution to output error before accounting for quantization is at most
\[
          \frac{\delta s-|D_0-s|}{(1-\delta)(1-s)+D_0}
          \le \frac{\delta s}{1-\delta+\delta s} .
\]
The maximum in $D_0$ is at $s$. At $s=a$ the right side would equal $\eps$. The uniform gap in omitted mass thus covers both quantizations. If $C<E$, the nominal summary costs $\exp(kC+o(k))$ bits by Section~\ref{app:power}, negligible at this order. If $C=E$, a capacity-achieving input must have deterministic conditional outputs and induce $P_*$. Since $P_*$ has full support these deterministic rows reach every output, so $P_*$ is uniform, $V_E=0$, and direct storage of the full list suffices. The upper bound follows by decreasing $z$ to the stated limit. The membership rule \eqref{eq:types} is fixed before seeing the values.

\subsection{When nominal information still determines the rate}\label{app:nominal}

\lead{Upper bound.}
Use a nominal summary of accuracy $a$ as in \eqref{eq:largeeps} and multiply its answer by $g'(a)$. The tangent bound of Section~\ref{app:anchors} applies to a scalar answer of either sign for any nominal compression scheme. Apply \eqref{eq:price} at error $a$.

\lead{Why the nominal lower bound at error $\eps$ needs improving.}
At $\delta>0$ it would give the correct first order but too small a second term if $V_C>0$. The late correction amplifies a weak signal when almost all sign entries can also be made opposite. We establish these two properties simultaneously. When $V_C=0$ the nominal lower bound already suffices, so assume $V_C>0$.

Take a capacity-achieving input $\pi$ attaining $V_C$. Write $P=\pi A$, $D=H(Y\mid X)$, so $H(P)=C+D$. Here $D>0$, since an optimizer supported on deterministic rows would give a uniform distribution on the outputs of those rows and information variance zero. Also $C>0$ since otherwise all rows agree. Fix
\[
           z<\sqrt{V_C}\Phi^{-1}(1-a),\qquad
           N=\lfloor \exp(k C+z\sqrt k)\rfloor .
\]
Draw $N$ input sequences independently from $\pi^{\otimes k}$ with product rows $p_i$. In row $i$ mark the set $E_i$ where
$p_i(y)>N e^{k^{1/4}} P^{\otimes k}(y)$.
The expected marked mass tends to $1-\Phi(z/\sqrt{V_C})>a$ by the ordinary central limit theorem for the joint information density. The expected $p_i$ mass of the union of the other marked sets is at most $e^{-k^{1/4}}$ by Markov's inequality for each other row at fixed $y$.

We also require that the average row be diffuse on most of its mass. Fix $\nu>0$ with $3\nu<D$. Truncate each row to $p'_i$ by setting entries to zero when $p_i(y)>e^{-k(D-\nu)}$ or $P^{\otimes k}(y)>e^{-k(C+D-\nu)}$. The mean missing mass tends to zero by the law of large numbers. Independence gives
\[
   \E\sum_y\left(N^{-1}\sum_i p'_i(y)\right)^2
       \le N^{-1}e^{-k(D-\nu)}+e^{-k(C+D-\nu)} .
\]
For the diagonal terms use the cap on each $p'_i$, for the other terms the bound on the truncated mean. Choose $\rho>0$ small. With probability tending to one a fixed positive fraction of the rows have marked mass above $a+5\rho$, by independence and the strictly larger limiting mean. The average missing mass and average mass of other marked sets tend to zero in probability. The displayed sum is at most $e^{-k(C+D-2\nu)}$ with probability tending to one. Thus we may fix the rows and keep a subset $I$ of size at least $cN$ with the following properties. Removing overlaps gives disjoint sets $G_i$, $i\in I$, with
\[
              p_i(G_i)>a+4\rho,\qquad
              p_i\left(\bigcup_{j\in I,\ j\ne i}G_j\right)<\rho .
\]
The average lost mass from truncation remains $o(1)$ and the squared norm of the truncated average over $I$ is at most $c^{-2}e^{-k(C+D-2\nu)}$.

Consider independent signs on the sets $G_i$, one per set, and separate independent signs on each remaining coordinate. Suppose $B\le c'|I|$ for a sufficiently small constant $c'>0$. A largest message cell has probability at least $2^{-B}$. The collection of remaining sign lists for which the fraction of set-sign assignments in this cell is at least $2^{-B-1}$ has probability at least $2^{-B-1}$ by averaging. On that collection apply the agreement estimate from Section~\ref{app:cell} with weights equal to the truncated average restricted to the remaining coordinates. There are two such remaining sign lists whose agreement has weight $o(1)$, since $B=O(N)$ and $D>2\nu$. The same holds for the true average by the truncation estimate.

In each of their two fibers of set-sign assignments at most $B+1$ of the $|I|$ set signs can be fixed. Consequently we may choose $i$ with sign free in both fibers and with agreement mass of the remaining signs under $p_i$ at most $\rho$. Indeed only $o(|I|)$ indices violate the mass bound. Choose opposite signs at that set, orienting their difference to agree with the sign of the remaining contribution to the nominal read. The contribution of other sets has absolute value at most $\rho$. The two arrays now share a message, yet after orientation their half-difference satisfies
\[
                   \mu>a+3\rho,\qquad d\ge1-2\rho .
\]
This contradicts \eqref{eq:cell} since $g(a)=\eps$, $g'\ge(1-\delta)/(1+\delta)$ and $\delta\le1/8$. Thus $B\gtrsim_z N$, and increasing $z$ gives the matching second term. This proves \eqref{eq:largeeps} for bits.

\lead{An antipodal test with both a signal and near saturation.}
For the continuous lower bound take the same rows, sets and truncations. Put $r=\lfloor |I|/4\rfloor$. Use one polynomial evaluation for each set $G_i$ (repeated on its entries) and one for each remaining coordinate. We show how to fix signs multiplying the remaining evaluations so that \emph{uniformly on the coefficient sphere}, all but fewer than half the rows in $I$ have both
\[
 \left|\sum_{y\ \mathrm{remaining}}p_i(y)v_y\right|\le\rho,
       \qquad p_i\{y\ \mathrm{remaining}: |v_y|<1\}\le\rho .
\]
Let $\bar p'$ denote the truncated average. For any $r$ exceptional positions their average truncated mass is at most $\sqrt{r}\|\bar p'\|_2=o(1)$, and restoring the deleted mass costs $o(1)$ on average. This proves the second property on all but a vanishing fraction of rows.

For the first, replace the remaining clipped evaluations by signs before multiplying by independent random signs $\xi_y$. The replacement costs $o(1)$ on average, uniformly, by the preceding estimate. Order the remaining nodes on the line. The replacement sign patterns $b_y$ can be chosen with at most $r$ changes by the degree bound, filling zeros from an adjacent interval of constant sign. There are at most $\exp(O(k(r+1)))$ such patterns on at most $n^k$ nodes. For each fixed pattern and row signs $\alpha_i$ consider
\[
  \sum_{y\ \mathrm{remaining}}\xi_y b_y
                        \left(|I|^{-1}\sum_{i\in I}\alpha_i p'_i(y)\right).
\]
The squared coefficients sum to at most $\|\bar p'\|_2^2\le c^{-2}\exp(-k(C+D-2\nu))$. The probability of exceeding $\rho/8$ is at most $\exp(-\rho^2/(128\|\bar p'\|_2^2))$ by the exponential moment bound for signs (with the zero case trivial). This absorbs the number of patterns and $2^{|I|}$ row sign choices, since $D>2\nu$. Hence there are fixed signs for which the average absolute remaining contribution is at most $\rho/8+o(1)$, by maximizing over row signs. This proves the claim.

If the state dimension were at most $r$, choose a colliding antipodal pair. Some row satisfies both tests and has its own set saturated, since at most $r$ set evaluations are unsaturated. Orient its own sign positively. Its nominal mean is above $a+2\rho$, and its mass of unsaturated entries is at most $2\rho$ including other sets. By \eqref{eq:tilt} its corrected answer exceeds $g(a)=\eps$, using $g'\ge(1-\delta)/(1+\delta)$ and $\delta\le1/8$. This contradicts the collision and proves \eqref{eq:largeeps} for real states as well.

\subsection{How the permissible transformations change}\label{app:transform}

The price $e^E$ is multiplicative on independent products by entropy subadditivity with equality for independent maximizing inputs. It is additive on labeled direct sums by maximizing the binary mixing entropy plus the average of the two branch entropies over branch probabilities. It is monotone under stochastic preprocessing of requests and deterministic postprocessing of token indices. The first operation reduces the convex hull of attainable laws. The second cannot increase entropy. Stochastic splitting of a token into several differently labeled tokens can increase $E$. The new labels can later be given distinct corrections and values. Thus $e^E$ is a spectral point for the more restrictive operations just listed. These operations are closed under direct sums and products.

For the matrices of Section~\ref{sec:product}, uniform input achieves the output entropy and mutual information maxima by symmetry and concavity. The conditional row entropies are constant within each matrix. Therefore $C$ is the entropy of the average row minus the entropy of the first row. This directly verifies the stated reversal. The borderline $\eps=\delta$ remains open for general products of a finite head.

\section{When a linear memory is strictly more expensive}\label{app:linear}

At a fixed bank of keys, many memories accumulate linear combinations of the values. The coefficients might depend on the entire bank. Can a powerful nonlinear readout compensate for the linearity of this write? We keep exactly the task of Section~\ref{app:product}, and impose one more condition on \emph{both} architectures. Normalize each final state coordinate to $[-1,1]$. After writing, an adversary may change every coordinate by up to $\sigma_k$, where
\[
              0<\sigma_k\longrightarrow0,\qquad
                         \log(1/\sigma_k)=o(k).
\]
An example is $1/k$. This is a condition on the final state. Transitions are evaluated exactly. Write $L_k$ for the minimum width if the final state is linear in the values, and $U_k$ if it need only be continuous. Allow arbitrary readout including the nominal request and late correction. The same results hold with affine summaries by subtracting the offset (the linear part still has row norm at most one).

For an input law $\pi$, take $P_{XY}(x,y)=\pi(x)A_{xy}$ and define
\begin{equation}\label{eq:wyner}
  J(P_{XY})=\min_{X\perp Y\mid Z} I(X,Y;Z),\qquad
            J(A)=\sup_\pi J(P_{XY}).
\end{equation}
The first expression is the common information of \citet{wyner}. The second takes the worst input law on a channel. We overload $J$ with the argument indicating a joint law or a channel. Finite auxiliaries suffice. Preserve the mixture of product measures and the average of their entropies by convexity in $|\mathcal X||\mathcal Y|$ dimensions. Thus at most $|\mathcal X||\mathcal Y|+1$ letters suffice and compactness gives the minimum. Data processing and the choices $Z=X$ or $Z=Y$ give $C(A)\le J(A)\le E(A)$.

\begin{theorem}[Linear writes with arbitrary readouts]\label{th:linear}
Under the assumptions of Theorem~\ref{th:product}, for either a single write or a one-pass state,
\[
\begin{array}{c|cc}
 &\lim k^{-1}\log U_k&\lim k^{-1}\log L_k\\ \hline
 \eps>\delta & C(A)&J(A)\\
 \eps<\delta & E(A)&E(A).
\end{array}
\]
The linear upper bounds use sums with nonnegative weights. The converse allows signed entries, even if only the final representation is linear. The same limits hold for a sufficiently small fixed $\sigma>0$ depending on the gap and tolerance.
\end{theorem}

\paragraph{Connection to an established theorem.}
The three quantities themselves are classical \citep[Fig.~2 and Theorem~1(a,b,f)]{crst}. With abundant shared randomness, channel simulation costs $C(A)$. Without shared randomness, part~(f) gives $J(A)$ when only the receiver needs the sampled output. If the sender must also know it, the cost is $E(A)$. Indeed, in part~(b) the sender can generate and transmit each shared bit at a cost of one communication bit. This brings the total rate to $E(A)$, and part~(a) requires at least $H(Y)$ for each input law. See also \citet{cuff}.

Our task has no sampled output and no supply of random bits. It asks for deterministic approximation of expectations with the values supplied \emph{before} the row. The central step below is to show why even a signed linear write with arbitrary robust readout must pay the unassisted simulation rate. Once we obtain the product mixture below, the exponential strong converse of \citet{yutan} suffices without preview. We also give a change-of-measure proof in the spirit of \citet{tyagi}, since it extends to a description of the whole request.

\subsection{Constructions}

\lead{Achieving $C$ with a continuous write.}
For $\eps>\delta$ use the nominal construction with a strictly smaller positive accuracy than $a$ in \eqref{eq:largeeps}, allowing slack. The resulting exact-state width has exponent $C$, by \eqref{eq:price}. After dividing the final vector by $\sqrt S$ each coordinate lies in $[-1,1]$ and each nominal row of the linear decoder has $\ell_1$ norm at most $\sqrt{S d}$ for final dimension $d$, since the concatenated public row has Euclidean norm at most one. Here $S\le n^k$ and $d\le e^{O(k)}$. Thus precision $e^{-O(k)}$ per coordinate suffices.

For completeness there is a continuous way to protect each such coordinate $x$ against fixed noise with just $O(k)$ final coordinates. Put $z=(x+1)/4$. Store the cosines and sines of $2\pi 2^j z$ for $0\le j\le c k$, for a sufficiently large constant $c$. From perturbed coordinates select any feasible scalar. At noise $\sigma\le 1/10$, the chord distance between feasible points is at most $2\sqrt{2}\sigma<2\sin(\pi/8)$. Thus two feasible choices have $2^j(z-z')$ within $1/8$ of an integer at each level by the chord distance bound. At level zero that integer must be zero. Doubling shows inductively it remains zero, so $|x-x'|\le 2^{-\lfloor ck\rfloor}/2$. This last expansion can be performed at the last transition. This construction does not make intermediate computations robust or ensure small encoder derivatives.

\lead{Achieving $J$ with a linear write.}
For any $R>J(A)$ there are row-stochastic matrices $D_k,F_k$ with inner dimension $\le e^{kR}$ and
\[
               \max_i\|(A^{\otimes k}-D_k F_k)_{i\cdot}\|_1=o(1).
\]
This is the zero shared randomness, no feedback case of classical channel simulation \citep[Theorem~1(f)]{crst}. We give details to specify the uniformity over nominal requests. For each empirical input distribution $\pi$ of denominator $k$ take a minimizing $Z$ in \eqref{eq:wyner}. Generate $\lceil e^{kR'}\rceil$ independent length-$k$ strings of $Z$, $J(A)<R'<R$. Average the corresponding product laws of $(X^k,Y^k)$ conditional on these strings. Each term factors between $X^k$ and $Y^k$. The expected $\ell_1$ error to $P_{XY}^{\otimes k}$ decays exponentially, uniformly in $\pi$.

Indeed put $T=(X,Y)$ and $i=\log(P_{T|Z}/P_T)$ on the joint support. Choose $J(A)<r<R'$. Drop contributions where the sum of information densities exceeds $kr$. Expected dropped mass decays exponentially by Chernoff's inequality. To see uniformity, $|i|\le-\log P_{TZ}$, so $\mathbb E i^2 e^{|i|/2}$ is bounded by a constant depending only on the alphabet sizes. The mean is at most $J(A)$. For the remaining terms the likelihood ratio to $P_T^{\otimes k}$ is at most $e^{kr}$ and has pointwise expectation at most one. The variance of its sample mean is at most $e^{-k(R'-r)}$. Integrate the expected absolute deviation from its mean and add twice the expected dropped mass.

Fix a successful mixture. Replace its input marginal by $\pi^{\otimes k}$, preserving its conditional output row at each input (choose any one component at a null input). This costs at most the original joint error again. The resulting conditional matrix factors stochastically through the mixture index. The average row error over strings of type $\pi$ is exponentially small since that type has probability at least $(k+1)^{-|\mathcal X|}$ under $\pi^{\otimes k}$. Indeed its counts are a mode of the multinomial, as follows by comparing factorials. Average $k^3$ independently chosen uniform simultaneous coordinate permutations of the matrix. For any one string of that type the mean error is exponentially small, and the probability of average error exceeding $k^{-1/2}$ is $e^{-\Omega(k^2)}$ by bounded differences. A union bound over strings fixes a good family. The type and permutation indices multiply the inner dimension by only a polynomial. This proves the claim.

Store $F_k v$ by accumulating nonnegative weighted sums. Read with $D_k$ and, when necessary, scale as in Section~\ref{app:nominal}. The nominal error is at most the row error plus $\sigma_k$. This suffices whenever $\eps>\delta$.

\lead{Achieving $E$ with a linear write.}
For $\eps<\delta$ retain all values in types of entropy at most $E+\eta$ for any fixed $\eta>0$. The omitted nominal mass tends uniformly to zero by concentration of frequencies about the mean row and uniform continuity of entropy. Correction changes mass by a factor at most $(1+\delta)/(1-\delta)$. Use the exact corrected weights of retained entries. The noise costs at most $\sigma_k$. Let $\eta$ decrease to zero. The converse for this regime follows from Theorem~\ref{th:product}, as does the $C$ lower bound for all writers.

\subsection{Why even signed linear summaries must pay the common information}

It suffices to use nominal requests. Let the stored vector be $Mv$ with $d$ coordinates. Each row of $M$ has $\ell_1$ norm at most one. For any requested probability row $p$, if $\|v\|_\infty\le1$ and $\|Mv\|_\infty\le\sigma_k$ the reader can see zero on both $v$ and $-v$. Thus $|p^\top v|\le\eps$. Applying \eqref{eq:lp}, there are signed coefficients $b_p$ satisfying
\begin{equation}\label{eq:duallinear}
               \|p^\top-b_p^\top M\|_1+\sigma_k\|b_p\|_1\le\eps .
\end{equation}
Indeed the left side minimized over $b_p$ is the support function of that intersection of boxes in direction $p$. This duality is where robustness enters. Without it the signed coefficients need not be controlled.

Fix any $\pi$ and weight row $p$ by the probability of its input string under $\pi^{\otimes k}$. The resulting joint law is $P=P_{XY}^{\otimes k}$. Replace each $p^\top$ by $|b_p|^\top |M|$ with entrywise absolute values, using the same input weights, to form a nonnegative matrix $Q_0$. It has total mass at most $\eps/\sigma_k$. Its overlap with $P$, the sum of entrywise minima, is at least $1-\eps$ because it dominates the signed approximation pointwise. Normalizing $Q_0$ gives a mixture $Q$ of at most $d$ product laws between input and output strings with overlap
\[
                  \tau\ge (1-\eps)/\max(1,\eps/\sigma_k)
                               = e^{-o(k)} .
\]

\lead{Reduction to the classical converse without preview.}
For clarity, \citet[Eq.~(10) and Theorem~2(iii)]{yutan} use a uniform common index. Write $Q=\sum_{j=1}^d w_j Q_j$ with each $Q_j$ a product between the two strings. For an integer $N\ge 2d$, assign $\lceil Nw_j/2\rceil$ of $N$ equally likely labels to $Q_j$. These counts sum to at most $N/2+d$. Fill any remaining labels with an arbitrary product law. The resulting law dominates $Q/2$ pointwise and so has overlap at least $\tau/2$ with $P$. If $k^{-1}\log d$ stayed strictly below $J(P_{XY})$ along a subsequence with a fixed gap, we could take $N=\lceil e^{kr}\rceil$ with $r$ strictly between the subsequence bound and $J(P_{XY})$. The cited theorem forces the overlap, one minus total variation, to vanish exponentially. This contradicts the bound above. Taking the supremum over $\pi$ yields the required lower bound. Thus arbitrary mixing weights need no additional strong converse.

\lead{An argument that retains the conditioning.}
For the preview extension we will need to track dependence even after restricting the target to its overlap with the product mixture. Put $R=\min(P,Q)/\tau$ and append to $R$ the conditional law of the mixture index $Z$ under $Q$. Then
\[
   D(R\|P)\le\log(1/\tau),\qquad
   D(R_{X^kY^kZ}\|Q_{X^kY^kZ})\le\log(1/\tau).
\]
Let $T_i=(X_i,Y_i)$, take an independent uniform index $I$ and write $V=(Z,T_{<I},I)$. The chain rule gives, under $R$,
\begin{align*}
 D(R_{T_I}\|P_{XY})+I(T_I;V)
     &=k^{-1}\{D(R\|P)+I(T^k;Z)\}\le k^{-1}\{\log(1/\tau)+\log d\},\\
 D(R_{T_I}\|P_{XY}) &\le k^{-1}\log(1/\tau),\\
 I(X_I;Y_I\mid V)&\le k^{-1}\log(1/\tau).
\end{align*}
For the second line use convexity and the divergence chain rule. For the third, expand the second divergence above conditional on $Z$ and the past. Under $Q$ the next pair has a product law given this conditioning, so each conditional divergence dominates the corresponding conditional mutual information under $R$.

To pass to the limit reduce $V$ to a bounded alphabet preserving the pair marginal and the averages of conditional joint entropy and conditional mutual information, using convexity in finite dimension. Along a subsequence realizing the lower limit of $k^{-1}\log d$, compactness and continuity of entropy give a witness in \eqref{eq:wyner} for $P_{XY}$ with mutual information no larger than that lower limit. Taking the supremum over $\pi$ proves Theorem~\ref{th:linear}. The argument applies on every subsequence. In particular a fixed exponent saving below $J$ with a linear state forces exponentially small admissible storage noise.

\subsection{What changes at a fixed storage precision?}\label{app:precisionfloor}

Take a fixed noise radius $0<\sigma<1/8$ at the end of the write. This changes where a linear state must start retaining individual values. The two errors do not simply add. Put
\[
             g(\sigma)=\frac{\sigma+\delta}{1+\delta\sigma}.
\]
The next statement concerns the linear writer, still with arbitrary readout. Ignore columns that are always zero and let $n$ denote the number of remaining columns of $A$.

\begin{theorem}[Linear state at fixed precision]\label{th:floor}
For $\eps<\sigma$ the task is impossible. At $\eps=\sigma$ the minimum width is exactly
\[
       L_k=
       \begin{cases}
         \operatorname{rank}_+(A^{\otimes k}), &\delta=0,\\
         n^k, &\delta>0 .
       \end{cases}
\]
Here $\operatorname{rank}_+$ is ordinary nonnegative rank. Off the two boundaries, at $\eps>\sigma$,
\[
   \lim k^{-1}\log L_k =
   \begin{cases}
        J(A), &\eps>g(\sigma),\\
        E(A), &\sigma<\eps<g(\sigma).
   \end{cases}
\]
In the second regime, if $J(A)<E(A)$, the expansion \eqref{eq:smalleps} holds for $L_k$ with
\[
            a=\frac{(\eps-\sigma)(1-\delta)}
                    {\delta(1+\sigma)(1-\eps)} .
\]
For $\sigma_k\to0$ with $\log(1/\sigma_k)=o(k)$ and $\eps=\delta>0$, the linear exponent is $E(A)$ as well.
\end{theorem}

Thus even in the range $\delta<\eps<g(\sigma)$ with $\sigma<\min(1/10,\eps)$, the continuous exponent is $C$ while the linear exponent is $E$. The statement does not determine the general linear exponent at $\eps=g(\sigma)>\sigma$. Nor does it determine the unrestricted continuous exponent at $\eps=\delta$.

\begin{proof}
\lead{The absolute floor.}
Use \eqref{eq:duallinear} for each required probability row $p$, including corrected rows. The minimum on the left is the exact worst-case error, since $b_p$ itself defines a linear decoder achieving that bound. Write $e=\|p^\top-b_p^\top M\|_1$. Then $\|b_p\|_1\ge 1-e$, so the objective is at least $\sigma+(1-\sigma)e$. At equality with $\eps=\sigma$ every row must be represented exactly with $\|b_p\|_1=1$. Summing the row entries shows that every used storage row has sum $1$ or $-1$ and is used only with that sign. After reorientation these are probability rows and the readout takes convex combinations. Conversely any such factorization suffices. For $\delta=0$ this is nonnegative rank since nonnegative factors of a stochastic matrix can be normalized this way. Its limiting $k$th root is the asymptotic nonnegative rank studied through the spectrum of nonnegative matrices by \citet{chee}. For $\delta>0$, for any supported column vary just its multiplier in one row containing it. The linear span of the original and modified rows contains that coordinate vector, so all $n^k$ coordinates are necessary. Storing the list suffices.

\lead{The shifted threshold.}
For $\eps>g(\sigma)$ the unassisted simulation in Section~\ref{app:linear} gives nominal error $\sigma+o(1)$, strictly below the required $a$ of \eqref{eq:largeeps}. The $J$ converse still holds. For $\sigma<\eps<g(\sigma)$, keeping all typical coordinates as in Section~\ref{app:linear} gives exponent at most $E$. To see necessity, let $P=P_*^{\otimes k}$ and let $\mathcal T$ be any set of columns. With $d$ stored coordinates, take a vertex of
\[
 \left\{v\in[-1,1]^{n^k}: v=\sigma\ \text{outside }\mathcal T,\
      Mv=\sigma M{\bf1},\ \ P^\top v=\sigma\right\}.
\]
The constant vector is feasible, and at most $d+1$ coordinates inside $\mathcal T$ are unsaturated. At both $v,-v$ the perturbed state may be zero. Use the multiplier $1+\delta v_j$ on $\mathcal T$ and $1-\delta$ elsewhere. The corrected mean at $v$ must be at most $\eps$ for every row. Multiply by each row's positive denominator and then average with the input mixture producing $P$. Writing $s=P(\mathcal T)$ and $m=\max_{j\in\mathcal T}P_j$ for a nonempty set gives
\begin{equation}\label{eq:robusttype}
     \sigma(1-\delta)(1-s)+s(\delta+\sigma)-\delta(d+1)m
          \le \eps\big[(1-\delta)(1-s)+s(1+\delta\sigma)\big].
\end{equation}
Thus $(d+1)m\ge(1+\sigma)(1-\eps)(s-a)$. Here $0<a<1$. The same sets of small atoms as in Section~\ref{app:output} give the stated lower expansion (if $E=0$ use the trivial one-coordinate bound). At $\eps=\delta$ with vanishing noise, $1-a$ is of order $\sigma_k$. For $E>0$ take the atoms of probability at most $e^{-k(E-\eta)}$ for any fixed $0<\eta<E$. Their total probability is $1-e^{-\Omega_\eta(k)}$ or greater by bounded independent surprisal increments. Since $\sigma_k=e^{-o(k)}$, \eqref{eq:robusttype} forces exponent at least $E-\eta$, proving the last assertion.

\lead{Sharpness of the omitted mass.}
Assume $J<E$ and use the common retained set of \eqref{eq:types} with the new $a$. Store its coordinates directly. Also store a nominal approximation to the omitted sum using a stochastic factorization of exponent strictly between $J$ and $E$. Restrict each row of $F_k$ to the omitted set and normalize by its remaining mass. Transfer this factor of mass to the corresponding column of $D_k$, dropping zero rows. This gives nominal error at most $\sigma s+o(1)$ on a row with omitted mass $s$ since the new decoding coefficients sum to $s+o(1)$ and the row approximation still has vanishing $\ell_1$ error.

Let $B$ be the retained mass after multiplication before normalizing and write $s(1+t)$ for the corresponding omitted mass. For $s>0$ use either $1-\delta$ or $1+\delta$ times the nominal omitted estimate. Bound errors before dividing by the denominator. Choosing the better endpoint using only the known weights gives error at most
\[
    \sigma B+s\min\{\delta+t+\sigma(1-\delta),
                   \delta-t+\sigma(1+\delta)\}+o(1)
       =\sigma B+s(\delta+\sigma-|t-\delta\sigma|)+o(1).
\]
After division by $B+s(1+t)$ the bound without the remainder is maximal at $t=\delta\sigma$, by monotonicity on the two intervals. There it decreases with $B\ge (1-\delta)(1-s)$. Consequently \eqref{eq:robusttype} with zero deficiency gives precisely the limiting tolerance criterion $s\le a$. The type construction leaves fixed slack covering the remainder. For $s=0$ only storage noise remains. This proves the expansion.
\end{proof}

\subsection{Composition and a strict ordering}\label{app:ordering}

$e^{J(A)}$ is a spectral point under stochastic transformations of the input and output separately, without free shared randomness. For a new input law use the induced old one and apply the reverse conditional input channel and the forward output channel locally to a witnessing joint law in \eqref{eq:wyner}. This preserves conditional independence and can only lower the information. For a block diagonal sum the branch is a common function of both variables and must be determined by $Z$, since two conditionally independent copies of the same branch agree surely. Thus the minimum equals the branch entropy plus the weighted branch minima. Optimize the weights. For a product and any joint input, generate each auxiliary conditionally on its own input using a witness for that factor's marginal law, then generate its output from the auxiliary. The input and output vectors are conditionally independent given the auxiliary vector. Its information cost is at most the sum of the two marginal costs, by entropy subadditivity on the auxiliaries and conditional independence of the auxiliaries given the pairs. Conversely independent inputs give the reverse bound by entropy subadditivity on the pairs conditional on any auxiliary for the product. These prove addition and multiplication of the exponential price.

For any strictly positive channel with distinct rows and $C>0$, $J>C$. At a capacity-achieving law equality would force $I(X;Z\mid Y)=I(Y;Z\mid X)=0$, by the chain rule and conditional independence. On the full rectangle of active inputs and outputs the conditional law of $Z$ would then be constant, forcing $I(X;Y)=0$. Also $J\le\log|\mathcal X|$. Either matrix in the comparison below has $E>\log 2$, so a single head already gives three different exponents.
Use the two matrices $A,B$ in Section~\ref{sec:product}. Compute in bits just for this comparison and let $h_2$ be binary entropy. Each channel first uses a binary symmetric channel, then independently erases the result with probability $e$. For $A$ the crossover is $p=5/99$ and $e=.01$. For $B$ the crossover is $\xi=10^{-5}$ and $e=1/2$. The uniform input maximizes output entropy and mutual information, giving $E/\log 2=h_2(e)+1-e$ and $C/\log 2=(1-e)(1-h_2(p))$ with the corresponding crossover in each formula.

For $A$ generate the binary symmetric channel through two independent flips of probability $t=(1-\sqrt{1-2p})/2$. Take the intermediate bit as $Z$. Its conditional entropy given input and output is the same for every input law by symmetry of the two conditional experiments. Its marginal entropy is largest at uniform input. Using $I(XY;Z)=I(X;Z)+I(Y;Z)-I(X;Y)$ under conditional independence gives
\[
            J(A)/\log 2\le 1.99(1-h_2(t))-.99(1-h_2(p))<.941 .
\]

For $B$ take uniform input and any witnessing mixture. In component $z$ let $s$ be the smaller input probability, $r$ the probability of a nonerasure, and $m$ the probability of revealing an incorrect bit. Independence gives $sr\le m$. Put $a=\min(s,r)$. If $s\le r$, the output probability $b$ of the bit opposite the more likely input is at most $2m$. Then $H(X,Y\mid Z=z)$ in bits is at most $h_2(a)+1+h_2(b)$. If $r<s$ take $b=0$ and bound the same entropy by $1+h_2(a)+a$. Since $\E m=\xi/2$, $\E a\le\sqrt{\xi/2}$ and $\E b\le\xi$, concavity gives
\[
           J(B)/\log 2\ge 1-h_2(\sqrt{\xi/2})-\sqrt{\xi/2}-h_2(\xi)>.974 .
\]
Here $H(X,Y)\ge2$ bits. In particular $e^{J(A)}<1.92$ and $e^{J(B)}>1.96$, although $e^{C(A)}>1.62>1.42>e^{C(B)}$. The reversal is strict with no zero entries or support masks. Both matrices use the same number of requests and tokens.

\subsection{Repeating the opening example}

\begin{corollary}\label{cor:repeat}
Use the rows $(.53,.47)$ and $(.47,.53)$ with $\sigma=1/16$, $\eps=.1$ and no correction. Let $D_k,L_k$ be the minimum continuous and linear dimensions on the $k$-fold product, respectively. Then $D_1=1$, $L_1=2$ and
\[
 \lim D_k^{1/k}=2e^{-h(.47)}\simeq1.001803,\qquad
 \lim L_k^{1/k}=2e^{h(.47)-2h(t)}\simeq1.060578 ,
\]
where $t=(1-\sqrt{.06})/2$ and $h$ denotes binary entropy in nats.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:intervals} treats $k=1$. The continuous protection in Section~\ref{app:linear} works at this fixed noise, and Theorem~\ref{th:floor} applies because $\eps>\sigma$. It remains to compute $C$ and $J$. Symmetry gives $C=\log 2-h(.47)$. We include the symmetric binary calculation of \citet{wyner} to check the maximization over priors in $J$.

Take uniform input and signs $X,Y$. For any witness $Z$ put $m=\E[X\mid Z]$, $n=\E[Y\mid Z]$. Conditional independence gives $\E[mn]=.06$. The function
\[
 f(u)=h((1+\sqrt u)/2)=\log 2-\sum_{j\ge1}\frac{u^j}{2j(2j-1)}
\]
is concave and decreasing on $[0,1]$. Hence $H(X,Y\mid Z)=\E[f(m^2)+f(n^2)]\le 2f(.06)$ since $\E[(m^2+n^2)/2]\ge .06$. Two independent flips with probability $t$ in succession produce the desired channel. Their intermediate sign attains equality. For any other input law this same construction keeps $H(Z\mid X,Y)$ unchanged by symmetry and can only decrease $H(Z)$. Thus the uniform input gives the supremum.
\end{proof}

The separation grows exponentially even though the less expensive state also grows. The limiting bases do not give a crossover length or the cost of evaluating either writer.

\section{A limited preview of the request}\label{sec:preview}

Fix $R\ge0$. Before writing, the reader sends a deterministic description $G=g_k(x^k)$ taking at most $\lfloor e^{kR}\rfloor$ values. The description concerns only the nominal request. The logit correction, if allowed, comes after the write. Both parties know $G$ throughout and any public tables may depend on it. We charge the largest memory cost over descriptions. There is no other communication until the reader sees the final state. A one-pass writer learns $G$ before the first arrival.

For a law $\pi$ on the request alphabet set
\[
 c_A(\pi)=I(X;Y),\qquad j_A(\pi)=J(P_{XY}),\qquad
 e_A(\pi)=H(Y),\qquad P_{XY}(x,y)=\pi(x)A_{xy}.
\]
For $f=c,j,e$ write $F=C,J,E$ respectively and put
\begin{equation}\label{eq:conditional}
 F_R(A)=\sup_{\pi}\ \min_{\substack{U-X-Y\\ I(X;U)\le R}}
       \sum_u P_U(u) f_A(P_{X|U=u}).
\end{equation}
The Markov chain means the conditional law of $Y$ given $(U,X)$ is still $A_X$. For fixed $\pi$ the entropy minimization is the helper formula of source coding with rate-limited side information \citep{wak}. The mutual information objective subtracts $H(Y\mid X)$ from that same entropy and has the usual information bottleneck interpretation \citep{bottle}. The middle objective is conditional Wyner common information \citep{cond}. In all three optimizations $U$ describes the request. The auxiliary $Z$ in $j_A$ plays a different role and can depend on the pair given $U$.

\lead{What the preview must accomplish.}
For a prescribed single-letter law with side information $U$, \citet[Theorems~2.7--2.8]{cond} identify the corresponding common information in coordination and channel synthesis. In their synthesis theorem take zero common randomness and identify their two terminals with $X,Y$. The bound on the sum rate then dominates the communication bound, giving the minimum of $I(X,Y;Z\mid U)$ subject to $X\perp Y\mid(U,Z)$. Minimizing separately at each $u$ gives the average of $j_A$ above when $U-X-Y$.

That comparison supplies the side information as part of an i.i.d.\ source. Here the writer learns only $G$, a function of the entire nominal request. Even with i.i.d.\ requests, conditioning on $G$ can couple all coordinates. Moreover, a storage scheme must handle every request assigned to a description, even a description of very small probability. In the upper bound we cover requests by conditional types and make the row approximation uniform within each type. In the converse we recover a single-letter auxiliary from $G$ and the past under a change of measure.

\begin{theorem}[Memory after a preview]\label{th:preview}
In the models of Theorems~\ref{th:product} and~\ref{th:linear}, the first-order limits for $\eps\ne\delta$ hold with $C_R,J_R,E_R$ in place of $C,J,E$. For continuous state the result also holds at every fixed final noise $0<\sigma\le1/10$. For linear state with fixed $0<\sigma<1/8$ and $\eps>\sigma$, the exponent is $J_R$ if $\eps>g(\sigma)$ and $E_R$ if $\eps<g(\sigma)$. For linear state with vanishing subexponential noise as in Section~\ref{app:linear} and $\eps=\delta>0$ it is $E_R$.
\end{theorem}

The first-order limit means $k^{-1}\log b_k$ for the stated minimum cost. The theorem concerns deterministic storage. The quantifier over input laws accounts for the requirement to serve every request, including the least favorable empirical mixtures.

\subsection{Regularity and a cover by descriptions}

All three functions $f_A$ are continuous. For $J(P)$ the fixed alphabet bound in Section~\ref{app:linear} gives lower semicontinuity by compactness. If $P'\to P$, write $P'=(1-\alpha)P+\alpha Q$ with $\alpha\to0$, using the smallest ratio $P'/P$ on the support of $P$. Including a branch indicator in the auxiliary costs at most the binary entropy of $\alpha$, and the cost within $Q$ is uniformly bounded. This gives upper semicontinuity. In \eqref{eq:conditional} one can preserve $\pi$, the average posterior entropy of $X$ and the average of $f_A$ by Carath\'eodory's theorem using at most $|\mathcal X|+2$ letters of $U$. The minimum exists, including at $R=0$ where the objective is just $f_A(\pi)$.

For an upper bound with $R>0$, choose $0<R'<R$. For each type $\pi$ of request words of length $k$, take an optimizer at $R'$ and approximate $\pi P_{U|X}$ by a joint type keeping its $X$ marginal. Round the counts within each $x$ separately, with error at most one per count. Uniform continuity on a fixed simplex changes both the rate and the objective by $o(1)$ uniformly, interpreting zero-weight terms as zero. Thus the resulting mutual information is at most $R'+o(1)$ and the objective is at most $F_{R'}(A)+o(1)$. As $R'\uparrow R$ this last rate tends to $F_R(A)$. Indeed an independent decision to omit a description at rate $R$ with probability $1-R'/R$ gives a feasible law at rate $R'$ at a uniformly vanishing extra cost.

A random uniform word of the resulting $U$ type has the prescribed joint type with any given $x^k$ of type $\pi$ with probability at least
\[
 (k+1)^{-|\mathcal X||\mathcal U|}e^{-k I(X;U)}.
\]
This follows by counting the $U$ type classes in the positions with each fixed $x$ and dividing by the total class size. The elementary type bounds used here are $e^{lH(q)}(l+1)^{-m}\le |T_q|\le e^{lH(q)}$ for a length $l$ type on $m$ symbols. The lower bound follows by evaluating the modal counts under $q^{\otimes l}$. Drawing a list of size the reciprocal of the probability bound times $1+k\log|\mathcal X|$, rounded up, covers that type for some list by a union bound. Send the type and first covering index. The total number of descriptions over all types is at most $\lfloor e^{kR}\rfloor$ for all large $k$. This construction works separately for each objective.

\subsection{Storage within a description}

Fix the chosen word $u^k$ and the joint type. It suffices to handle \emph{every} $x^k$ of that conditional type with the same writer. Let $\pi_u$ be the conditional input law, $q_u=\pi_u A$, and $q=\prod_i q_{u_i}$. Denote the conditional averages of $c_A,j_A,e_A$ for this type by $\bar c,\bar j,\bar e$.

\lead{Continuous and bit storage.}
For $p=\prod_i A_{x_i}$ the random variables $\log(p(Y^k)/q(Y^k))$ and $-\log q(Y^k)$ under $p$ have means $k\bar c,k\bar e$ and variances $O(k)$ uniformly. The terms from $\log A$ are bounded on the fixed support. For the other terms the sum of the second moments is
\[
       \sum_i\sum_y q_{u_i}(y)\log^2 q_{u_i}(y)=O(k)
\]
by grouping equal letters of $u^k$ and using the prescribed counts of $x$. For any fixed $\eta>0$ the envelope $e^{k(\bar c+\eta)}q$ therefore loses $o(1)$ mass from every row. Use Theorem~\ref{th:oneuse} at a fixed positive accuracy below the nominal allowance in \eqref{eq:largeeps} and apply \eqref{eq:tilt}. The polynomial factors in $k$ do not change the exponent. The protection of Section~\ref{app:linear} applies to continuous state since one may cap envelope entries by one. For the entropy bound retain the coordinates with $q(y^k)\ge e^{-k(\bar e+\eta)}$. All rows lose $o(1)$ mass and there are at most $e^{k(\bar e+\eta)}$ retained coordinates. Fixed accuracy quantization suffices for bits. For real states one can store the entries directly, protecting them as needed for continuous writes. Linear storage incurs at most $\sigma_k+o(1)$ or $\sigma+o(1)$ in the respective noise models.

\lead{Linear storage at the common-information rate.}
Use the stochastic factorization construction of Section~\ref{app:linear} on the independent pair laws $\pi_{u_i}(x) A_{xy}$. Choose a minimizing auxiliary separately for each $u$, with the same fixed alphabet bound. Generate $\lceil e^{k(\bar j+\eta)}\rceil$ independent strings from the product of the auxiliary laws. The information density sum has mean $k\bar j$. The uniform exponential moment estimate there bounds the tail above $k(\bar j+\eta/2)$ exponentially also for these independent, possibly unequal summands. The same variance argument gives exponentially small expected joint error. After restoring the prescribed input law, the prescribed conditional type has probability at least $(k+1)^{-|\mathcal X||\mathcal U|}$. Permuting the pairs of coordinates within each group of equal $u$ acts transitively on this conditional type and preserves the channel. The $k^3$ permutation argument gives vanishing error uniformly. The writer uses only the factorization for the received description. In particular the number of description words does not multiply the width. The nominal and corrected error bounds now follow as before. Let $\eta$ decrease to zero and $R'$ increase to $R$. At $R=0$ use the preceding theorems directly.

\subsection{A common reduction for converses}\label{sec:tilted}

Fix any input law $\pi$ and let $P=P_0^{\otimes k}$ for the pair law $P_0(x,y)=\pi(x)A_{xy}$. Write $T_i=(X_i,Y_i)$. Include the deterministic description $G=g_k(X^k)$ in all laws. In each converse we construct a law $S$ on the pairs satisfying
\[
                        D(S\|P)=o(k).
\]
Use an independent uniform index $I$ and put $(X,Y)=T_I$, $U=(G,T_{<I},I)$. Under $S$ the chain rule gives
\begin{align}
 D(S_{T_I}\|P_0)+I_S(T_I;U)
       &= k^{-1}\{D(S\|P)+H_S(G)\}\le R+o(1),\label{eq:cue-cost}\\
 D(S_{T_I}\|P_0)&\le k^{-1}D(S\|P)=o(1).\label{eq:cue-pair}
\end{align}
The second line follows by convexity and the chain rule without $G$. To check the channel condition, expand $D(S\|P)$ in the order $G,X_1,Y_1,\ldots,X_k,Y_k$. Under $P$ the conditional law of $Y_i$ given $G,T_{<i},X_i$ is $A_{X_i}$ even though $G$ can depend on future inputs. Consequently
\begin{equation}\label{eq:cue-defect}
 I_S(Y;U\mid X)\le \E_S D(S_{Y|X,U}\|A_X)\le k^{-1}D(S\|P)=o(1).
\end{equation}
This is where the restriction to a description of the nominal request matters.

\lead{The capacity bound.}
Let $b$ be the maximum bit count or continuous width. Use only nominal requests. For each nonempty description class, Theorem~\ref{th:oneuse} provides a cap vector $a_g$ of mass $s_g=O_\eps(b)$ retaining at least $1-\eps-\lambda$ of every row, for fixed small $\lambda>0$. The same converse applies in the presence of noise by choosing zero perturbation. Take
\[
   S(x^k,y^k)=\pi^{\otimes k}(x^k)
     \min\{p_{x^k}(y^k),a_{g_k(x^k)}(y^k)\}/\tau,
\]
where $p_{x^k}$ is the product row and $\tau\ge1-\eps-\lambda$ normalizes. Thus $D(S\|P)=O(1)$. Comparison to $\pi^{\otimes k}(x^k)a_{g_k(x^k)}(y^k)/s_{g_k(x^k)}$ gives
\[
  k I_S(X;Y\mid U)
     \le I_S(X^k;Y^k\mid G)
     \le \log(\max_g s_g/\tau)\le \log b+O_\eps(1).
\]
For the first inequality expand both strings' entropies given $G$ and condition each individual past further on the other past. For the second, divergence to that comparison law dominates the conditional mutual information.

\lead{The common-information bound.}
For a linear width $b$ apply \eqref{eq:duallinear} using the matrix selected by each description. Weight inputs by $\pi^{\otimes k}$ and replace both factors by entrywise absolute values as in Section~\ref{app:linear}. Normalization gives a law $Q$ with overlap $\tau\ge(1-\eps)/\max(1,\eps/\sigma_k)$ with $P$, using $\sigma_k=\sigma$ for fixed noise. Its latent index $Z$ has at most $b$ letters, reused across the description classes. Given $G,Z$ the strings $X^k,Y^k$ are independent under $Q$. Indeed in each class and component the weight on $x^k$ includes the indicator of the class and the factor on $y^k$ is fixed.

Treating $(G,Z)$ as one common index would give a mixture of at most $e^{kR}b$ products. The unconditional rounding argument would then give only $\liminf k^{-1}\log b\ge J(A)-R$ after maximizing over the prior. It would discard the restriction that $G$ is chosen from the request alone. We therefore keep $G$ separate.

Take $S=\min(P,Q)/\tau$ and append $Z$ according to $Q$ given the strings. The two divergences of Section~\ref{app:linear} are $o(k)$, now also including $G$. Expanding the second one given $G,Z$ and successively the past pairs gives
\[
     I_S(X;Y\mid U,Z)=o(1),\qquad
     k I_S(X,Y;Z\mid U)=I_S(T^k;Z\mid G)\le\log b .
\]
Conditional independence for the first estimate is required under $Q$. Under $S$ its failure is bounded by the divergence.

\lead{The entropy bound.}
It suffices to exhibit sets $\mathcal B_g$ with sizes at most $b e^{o(k)}$ and $P\{Y^k\in\mathcal B_G\}\ge e^{-o(k)}$. Condition $P$ on this event to obtain $S$. Then $D(S\|P)=o(k)$ and
\[
 kH_S(Y\mid U)\le H_S(Y^k\mid G)\le\log b+o(k).
\]
Fix a class of positive probability and let $w=P_{Y^k|G=g}$, a mixture of its rows. In each construction the retained mass bound is uniform in the class.
\begin{itemize}
\item For continuous state with $\eps<\delta$, the unsaturated coordinates at the polynomial collision in Section~\ref{app:cell} have cardinality at most $b$ and $w$-mass at least $1-a$, with $a$ from \eqref{eq:smalleps}.
\item For bits with $\eps<\delta$ retain atoms of $w$ of mass at least $\kappa/b$ for a small constant $\kappa>0$. On the rest the sum of squared weights is at most $\kappa/b$. In the largest message cell the agreement estimate of Section~\ref{app:cell} yields two sign lists agreeing on at most $\sqrt{2\kappa\log 2}$ of that remaining mass. Their total disagreement has mass at most $a$, so the retained mass is at least $1-a-\sqrt{2\kappa\log 2}$.
\item For linear state in the shifted entropy regime take $a$ from Theorem~\ref{th:floor} at the actual noise $\sigma_k$. Apply \eqref{eq:robusttype} to $w$ and the set of atoms of mass below
\[
             \frac{(1+\sigma_k)(1-\eps)(1-a)}{2(b+1)} .
\]
The proof of that inequality only used the mixture property. These atoms have mass at most $(1+a)/2$. Retain the rest. Now $1-a$ is positive and constant for fixed noise, or of order $\sigma_k$ at $\eps=\delta$ with vanishing noise. Either gives the required bounds. For $\eps<\delta$ with vanishing noise the continuous bound suffices.
\end{itemize}

\lead{Taking limits.}
In the middle bound, for each $u$ reduce the alphabet of $Z$ by preserving the pair distribution and the averages over $Z$ of the joint entropy and mutual information of that pair. This uses at most $|\mathcal X||\mathcal Y|+2$ letters. Then reduce $U$ by preserving the pair distribution, the averages of $H(X),H(Y),H(X,Y)$ within each $u$, and in the middle bound also the last two averages within each $(u,z)$, averaged over $z$ given $u$. This uses at most $|\mathcal X||\mathcal Y|+5$ letters. These reductions preserve all the entropy constraints and objectives above. Along a subsequence realizing the lower limit of $k^{-1}\log b$, take a further subsequence of the reduced laws converging on these fixed alphabets. Equations~\eqref{eq:cue-cost}--\eqref{eq:cue-defect} give the prescribed pair law, $I(X;U)\le R$ and $U-X-Y$ in the limit. In the middle bound $X,Y$ are independent conditional on $U,Z$, so the limiting information cost is at least the average of the conditional minima in \eqref{eq:conditional}. In all cases the lower limit is at least the minimum for this $\pi$. Taking the supremum proves Theorem~\ref{th:preview}.\hfill$\square$

\subsection{Which preview bounds follow from the one-helper converse?}\label{sec:helper-reduction}

The capacity and entropy lower bounds above also follow from classical source coding once the storage arguments have supplied the caps and lists. We give the reduction to separate this input from the common-information bound. Keep the i.i.d.\ pair law $P$ and the deterministic description $G$ of $X^k$. Put
\[
 h_\pi(R)=\min_{U-X-Y,\,I(X;U)\le R} H(Y\mid U).
\]
In the one-helper problem the two encoders observe $X^k$ and $Y^k$ separately and the decoder recovers $Y^k$. At helper rate $R$ the minimum second rate is $h_\pi(R)$ by the Ahlswede--K\"orner--Wyner region. Outside that region the probability of correct decoding is exponentially small \citep[Theorems~1 and~3, Property~4(d)]{oohama}.

Suppose each $g$ specifies a list $\mathcal L_g$ of at most $N_k$ output words and $P\{Y^k\in\mathcal L_G\}\ge e^{-o(k)}$. We may take $N_k$ to be a positive integer. Assign all output words independently and uniformly to $2N_k$ bins. The helper sends $G$. The other encoder sends the bin of $Y^k$ without seeing $G$. Decode the unique word in that bin on the indicated list, using a default on failure. Given a pair with list membership, the probability over the assignment of any competing word in the bin is at most $(N_k-1)/(2N_k)$. Some fixed assignment thus succeeds with probability at least half the list probability. It follows that
\[
                 \liminf_{k\to\infty} k^{-1}\log N_k\ge h_\pi(R).
\]
Indeed a subsequence with a fixed rate deficit would violate the exponential converse, since $k^{-1}\log 2$ vanishes. The entropy lists already have size at most $b e^{o(k)}$, which gives the $E_R$ bound upon maximizing over $\pi$.

For the capacity bound, the caps $a_g$ above have mass $O_\eps(b)$ and retain at least a fixed $\rho>0$ from every row. On the support of $P$ the variable
\[
       W=\min\{1,a_G(Y^k)/p_{X^k}(Y^k)\}
\]
has expectation at least $\rho$. Thus $P\{W\ge\rho/2\}\ge\rho/2$. For every $\eta>0$ the law of large numbers applied to the conditional self-information gives
$p_{X^k}(Y^k)\ge e^{-k(H(Y\mid X)+\eta)}$ with probability tending to one. Consequently the lists
\[
 \mathcal L_g=\{y^k:a_g(y^k)\ge(\rho/2)e^{-k(H(Y\mid X)+\eta)}\}
\]
have membership probability bounded away from zero and size at most
$O_\eps(b/\rho)e^{k(H(Y\mid X)+\eta)}$.
Letting $\eta$ tend to zero gives a lower bound of $h_\pi(R)-H(Y\mid X)$ on the storage exponent. This equals the minimum of $I(X;Y\mid U)$ under the same constraints, since $U-X-Y$. Maximizing recovers $C_R$. For $J_R$ the signed storage argument supplies an overlapping mixture of products conditional on the description. A list of decodable words does not express that constraint.

\section{How much preview removes the gap?}\label{sec:gap}

\begin{corollary}\label{cor:strict}
Suppose $A$ is strictly positive with $m_0$ distinct rows and at least two columns. Then
\[
           C_R(A)<J_R(A)<E_R(A)\qquad(0\le R<\log m_0).
\]
At $R\ge\log m_0$ the rates are $0,0,\max_x H(A_x)$, respectively. Thus at nominal requests and common small storage noise, any fixed rate below full disclosure of the distinct rows leaves an exponential cost for linearity.
\end{corollary}

\begin{proof}
Use a uniform prior on one representative of each row. If a conditional average of $c_A$ is zero, then every posterior sees only one distinct row, so the description reveals the representative. This requires rate $\log m_0$. Compactness gives $C_R>0$ below this rate. For fixed $R$ the minimum in \eqref{eq:conditional} for $c_A$ is upper semicontinuous in $\pi$. At $R=0$ this is immediate. At $R>0$ mix an optimal kernel $P_{U|X}$ with an arbitrarily small probability of sending nothing, marking that choice. Extend the kernel on unused inputs arbitrarily. Its rate is now strictly below $R$, so it works for all nearby priors with continuous cost. Let the omission probability decrease to zero.

Take a maximizing prior for $C_R$ and an optimizing description for the middle objective at that prior. At least one of its positive-weight posteriors has positive mutual information. The equality argument of Section~\ref{app:ordering} applies to each such posterior on its active rows, giving $j_A>c_A$ there. Thus the middle average strictly exceeds $C_R$.

To prove the other inequality, let $Z$ have conditional rows $(A_x-\gamma u)/(1-\gamma)$, where $u$ is uniform on the $n$ columns and $\gamma>0$ is small. Obtain $Y$ from $Z$ by replacing it with an independent uniform symbol with probability $\gamma$. This realizes the channel with $X\perp Y\mid Z$. All entries of the first channel are uniformly bounded below for small $\gamma$. Therefore $H(Z)-H(Y)=O_A(\gamma)$ uniformly over priors. Given $X=x,Y=y$ the probability of $Z\ne y$ is
\[
        \frac{\gamma}{n A_{xy}}\Pr\{Z\ne y\mid X=x\},
\]
between two positive constant multiples of $\gamma$. Thus $H(Z\mid X,Y)$ is at least a constant times $\gamma\log(1/\gamma)$. Fixing a sufficiently small $\gamma$ gives $j_A\le e_A-\beta_A$ for some $\beta_A>0$ at every prior. Average using an entropy-minimizing description and then take the supremum. At full disclosure send the distinct row. A prior on a single maximum-entropy row shows the entropy bound is tight.
\end{proof}

\subsection{A binary preview curve}

For the symmetric binary channel of crossover $p=.47$, let $h$ be binary entropy in nats, and choose $t\in[0,1/2]$ by $h(t)=\log 2-R$ for $0\le R\le\log 2$. Then
\begin{equation}\label{eq:gerber}
 E_R=h(p+(1-2p)t),\qquad C_R=E_R-h(p).
\end{equation}
The value of $J_R$ at this rate is the lower convex envelope of the graph
\[
          (h(s),j_A((s,1-s))),\qquad 0\le s\le1/2,
\]
evaluated at $h(t)$. This gives a one-variable convexification of the ordinary binary prior problem, without assuming that the best description is itself one binary symmetric channel.

To verify the formulas, all three objectives $f_A$ are concave in the prior. For $j_A$ fix a stochastic factorization from $X$ through $Z$ to $Y$. Then $H(Z)$ is concave and $H(Z\mid X,Y)$ linear in the prior. Take the infimum over all factorizations of $A$. This gives $j_A$ even for a prior with missing inputs because one can add dedicated auxiliary letters for the missing rows.

At uniform input, symmetrize any list of posteriors by pairing each one with its reflection at half weight. This preserves both objective and rate. Conversely every mixture of such pairs is realized by a disclosed choice of binary symmetric channel from $X$ to $U$. For this fixed description kernel, mutual information with $X$ and the average posterior cost are concave in the prior, the latter by concavity applied within each description. Both are symmetric and hence maximal at uniform input. This proves that uniform input is hardest. Each lower convex envelope is nonnegative and starts at its minimum, since mixtures of rows cannot reduce the row entropy below $h(p)$ here. It is therefore nondecreasing, so the constraint on average posterior entropy binds without loss. For output entropy the graph is already convex by Mrs.\ Gerber's lemma \citep{gerber}. Subtracting the constant conditional row entropy proves \eqref{eq:gerber}.

\subsection{Allocating preview across different addresses}

\begin{proposition}\label{prop:split}
Write $f_A(\pi,r)$ for the inner minimum in \eqref{eq:conditional} at prior $\pi$ and rate $r$. For $F=C,J,E$ and arbitrary finite channels $A,B$,
\[
 F_R(A\otimes B)=\sup_{\pi_1,\pi_2}\min_{0\le r\le R}
                      \{f_A(\pi_1,r)+f_B(\pi_2,R-r)\}.
\]
The division of rate may depend on the marginal priors. When each channel has a single hardest prior valid at every rate, the right hand side simplifies to $\min_r\{F_r(A)+F_{R-r}(B)\}$. This includes two symmetric binary channels, possibly with different crossover probabilities.
\end{proposition}

\begin{proof}
For each fixed prior the constrained minimum is convex and nonincreasing in the rate, by time sharing with a disclosed independent choice. It is right continuous at zero by the fixed cardinality bound and compactness. Thus a minimizing split exists.

For any joint input law with marginals $\pi_1,\pi_2$, choose the split on the right. Use separate description kernels with independent randomization given the inputs, optimized for their marginal laws. The joint information cost is at most the sum of the separate costs by entropy subadditivity. At each pair of descriptions the joint objective is at most the sum of its marginal objectives, by entropy subadditivity for $c,e$ and the product witness of Section~\ref{app:ordering} for $j$. For each marginal, forgetting the other description can only increase the average objective by concavity in the prior, which the preceding factorization argument establishes for all finite channels. This proves the upper bound.

With independent priors on the two inputs, condition on any joint description $U$. Write $T_i=(X_i,Y_i)$ for the two pairs. For the second pair take the description $(U,T_1)$, for the first $U$. Their information costs add to $I(X_1,X_2;U)$, by independence and the fact that $Y_1$ adds no information given $U,X_1$. For $e$ the entropy chain rule and further conditioning give
\[
 H(Y_1,Y_2\mid U)\ge H(Y_1\mid U)+H(Y_2\mid U,T_1).
\]
For $c$ subtract the conditional row entropies. For $j$ split $I(T_1,T_2;Z\mid U)$ in the same order. Given $U,Z$ the input and output vectors are independent. Conditioning further on $T_1$ preserves this independence for the second pair. Thus for each objective the joint cost is bounded below by the sum of the separate minima at $r=I(X_1;U)$ and $R-r\ge I(X_2;U,T_1)$. Minimize over the split and take the supremum over the two priors.
\end{proof}

\section{What the separation asks of an architecture}

The comparison identifies \emph{where} nonlinearity must occur. Given fixed keys and controls, a recurrence that is affine in its previous state and incoming values with coefficients independent of those values still has a final state affine in the value array. Theorem~\ref{th:linear} applies regardless of how the coefficients are obtained. A nonlinear computation performed only by the reader cannot buy the lower exponent in the presence of the stated storage noise. A nonlinear computation before the final state is stored can. In the two-value example the only change needed is a scalar transformation after averaging.

At product scale the upper construction has a less favorable computational interpretation. The public row list can be large, terminal maps may be expensive to evaluate, and the protection against final storage noise allows increasingly rapid changes in the encoding function. The model imposes no bound on transition derivatives or the cost of representing public parameters. At fixed key dimension or on a short list, the finite tests can be more informative than the asymptotic prices. In particular the price of a repeated address should not be used as a proxy for the size of an individual trained cache.

Several questions remain. The unrestricted cost at $\eps=\delta$ and the linear cost at $\eps=g(\sigma)>\sigma$ are open here. We do not characterize linear storage with arbitrarily ill-conditioned readout in the absence of noise. Finding a computationally practical nonlinear writer with guarantees under noise at every update, or deriving a corresponding comparison under restrictions linking keys and values, would bring the distinction closer to deployed models.

\section{Verification and research tools}\label{sec:check}

OpenAI Codex (GPT-6) contributed substantially to the mathematical results, proofs, literature searches, manuscript, verification programs and Lean formalization under the author's direction. The verification companion's statement map (\texttt{PROOFS.md}) identifies individual Lean results and the arguments needed to use them. The replay instructions are in \texttt{VERIFY.md}. Lean checks the explicit rational scalar and its use on two copies, the general continuous orientation obstruction with the sixteen-step witness, the linear lower bound for every power of the 53/47 head including the one- and two-copy instances, and the three-coordinate upper bound. It checks both directions of \eqref{eq:lp} and the mass and overlap estimates for the absolute factors, allowing a distinct measurement matrix per description. It also verifies the exact signed representation with coefficient norm one forced at the noise floor, the nominal-to-corrected error bound and the algebra of the shifted omission threshold. Independent exact calculations cover the finite example and the numerical rate comparisons.

The general path construction, channel and entropy arguments, asymptotic rates, preview theorem and composition results rely on the written proofs. In particular, the formal overlap estimate ends before the common-information converse. The uniform-index rounding, the reduction to one-helper source coding and the passage from a deterministic preview to a conditional optimization are written arguments. There is no empirical performance or latency claim.

\end{document}